\PassOptionsToPackage{unicode,bookmarksnumbered}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[11pt,a4paper]{amsart}

\usepackage[a4paper,textwidth=132mm,hmarginratio=1:1,top=27mm,bottom=30mm,headheight=14pt,headsep=8mm,
  footskip=11mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{textcomp}
\usepackage{tgpagella}
\usepackage[scale=0.92]{tgheros}
\usepackage{tgcursor}
\usepackage{amssymb}
\usepackage{newpxmath}
\usepackage{bm}
\usepackage[protrusion=true,expansion=true]{microtype}
\SetExpansion
  [ name = ahm-uniform ]
  { encoding = T1, family = qpl }
  { }
\SetProtrusion
  [ name = ahm-palatino-default ]
  { encoding = T1, family = qpl }
  {
    A = {50,50}, D = {,50}, J = {50,}, K = {,50}, L = {,50}, O = {25,},
    T = {50,50}, V = {50,50}, W = {50,50}, X = {50,50}, Y = {50,50}, b = {,25},
    d = {25,30}, f = {,50}, g = {,100}, k = {,50}, p = {,50}, q = {50,},
    r = {,50}, t = {,50}, v = {75,50}, w = {50,50}, x = {50,50}, y = {50,70},
    1 = {100,50}, 2 = {25,50}, 4 = {50,}, 6 = {50,}, 9 = {25,}, \AE = {100,},
    \OE = {25,}, . = {,700}, {,} = {,500}, : = {,500}, ; = {,500}, ! = {,100},
    ? = {,200}, @ = {50,50}, ~ = {200,250}, & = {50,100}, \% = {100,100}, * = {200,200},
    + = {250,250}, ( = {100,}, ) = {,300}, / = {200,300}, - = {400,500}, \textendash = {300,300},
    \textemdash = {200,200}, \textquoteleft = {500,700}, \textquoteright = {500,700}, \textquotedblleft = {300,400}, \textquotedblright = {300,400}, \textbackslash = {200,300},
    \quotesinglbase = {400,400}, \quotedblbase = {400,400}, \guilsinglleft = {400,400}, \guilsinglright = {300,500}, \guillemotleft = {300,300}, \guillemotright = {200,400},
    \textexclamdown = {100,}, \textquestiondown = {100,}, \textbraceleft = {400,200}, \textbraceright = {200,400}, \textless = {200,100}, \textgreater = {100,200}
  }
\SetProtrusion
  [ name = ahm-palatino-it ]
  { encoding = T1, family = qpl, shape = {it,sl} }
  {
    A = {50,50}, \AE = {50,}, B = {50,}, C = {50,}, D = {50,50}, E = {50,},
    F = {50,}, G = {50,}, H = {50,}, K = {50,}, L = {50,}, O = {50,},
    \OE = {50,}, P = {50,}, Q = {50,}, R = {50,}, S = {50,}, $ = {50,},
    T = {100,}, U = {50,}, V = {100,50}, W = {50,}, X = {50,}, Y = {100,50},
    b = {,50}, c = {25,}, g = {75,}, i = {25,}, m = {,50}, n = {,50},
    p = {,25}, q = {25,}, x = {,50}, 1 = {100,}, 2 = {50,}, 4 = {50,},
    7 = {50,}, . = {,500}, {,} = {,500}, : = {,300}, ; = {,300}, ? = {,300},
    & = {50,50}, \% = {100,100}, * = {200,200}, + = {150,200}, @ = {50,50}, ~ = {200,150},
    ( = {200,}, ) = {,200}, / = {100,200}, - = {300,500}, \textendash = {300,300}, \textemdash = {200,200},
    \textquoteleft = {700,400}, \textquoteright = {700,400}, \textquotedblleft = {500,300}, \textquotedblright = {500,300}, _ = {100,100}, \textbackslash = {100,200},
    \quotesinglbase = {500,500}, \quotedblbase = {400,400}, \guilsinglleft = {400,400}, \guilsinglright = {300,500}, \guillemotleft = {300,300}, \guillemotright = {300,300},
    \textexclamdown = {100,}, \textquestiondown = {200,}, \textbraceleft = {200,100}, \textbraceright = {200,200}, \textless = {300,100}, \textgreater = {200,100}
  }
\SetProtrusion
  [ name = ahm-palatino-sc, load = ahm-palatino-default ]
  { encoding = T1, family = qpl, shape = sc }
  {
    a = {50,50}, \ae = {50,}, b = {0,0}, d = {0,0}, f = {0,0}, g = {0,0},
    j = {50,}, l = {,50}, o = {0,0}, p = {0,0}, q = {0,}, r = {,0},
    t = {50,50}, y = {50,50}
  }
\makeatletter
\def \rs@qpl{qpl}
\AddToHook{selectfont}{\edef\rs@fam{\f@family}\ifx\rs@fam\rs@qpl
  \fontdimen4\font=\dimexpr\fontdimen2\font/3\relax
  \fontdimen7\font=\dimexpr\fontdimen2\font/3\relax\fi}
\makeatother

\usepackage{graphicx}
\usepackage{booktabs,array,longtable,tabularx}
\usepackage{xltabular}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage{xcolor}
\usepackage{needspace}
\usepackage{fancyhdr}
\usepackage{tikz}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta,calc,positioning,fit,cd,backgrounds,decorations.pathreplacing}
\usepackage[font=small,labelfont=sc,labelsep=period,justification=justified,singlelinecheck=true,skip=6pt]{caption}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage{aliascnt}
\usepackage{bm}
\def\AHMtitle{Beyond Grothendieck II}
\def\AHMsubtitle{The geometry of mathematical agency: the order of the possible and the price of decision}
\def\AHMshorttitle{Beyond Grothendieck II}
\def\AHMauthor{Vincent Liu}
\def\AHMaffiliation{WiseMotif.ai}
\def\AHMaffiliationurl{https://wisemotif.ai}
\def\AHMemail{vincent.liu@wisemotif.ai}
\def\AHMorcid{https://orcid.org/0009-0000-8718-222X}
\def\AHMversion{Preprint \textperiodcentered\ 1.0.0}
\def\AHMdate{December 2026}
\def\AHMdoi{}
\def\AHMlicence{CC BY 4.0}
\def\AHMmsc{06A15, 68Q32 (primary), 03B35, 68V15 (secondary)}
\def\AHMkeywords{conservative extensions, point queries, residual orders, minimax depth, certificates, distinguishing words}
\hypersetup{pdftitle={Beyond Grothendieck II. The geometry of mathematical agency: the order of the possible and the price of decision}, pdfauthor={Vincent Liu}, pdfsubject={A research paper of the GAI-MUA programme}, pdfkeywords={conservative extensions, point queries, residual orders, minimax depth, certificates, distinguishing words}}

\AtBeginDocument{\urlstyle{same}}
\numberwithin{equation}{section}

\definecolor{ahmteal}{HTML}{0B5F63}      
\definecolor{ahmrule}{HTML}{A7C2C5}
\definecolor{ahmgrey}{HTML}{4A575B}
\hypersetup{colorlinks=true,linkcolor=ahmteal,citecolor=ahmteal,urlcolor=ahmteal,filecolor=ahmteal,
  bookmarksdepth=3,pdfstartview=FitH}

\fancypagestyle{ahmfirst}{\fancyhf{}\fancyfoot[C]{\footnotesize\thepage}}
\fancypagestyle{ahmpart}{\fancyhf{}}

\makeatletter
\newcommand{\AHMmaketitle}[1]{%
  \thispagestyle{ahmfirst}%
  \begingroup\parindent\z@
  \vspace*{-6mm}%
  {\footnotesize\color{ahmgrey}\AHMversion\enspace\textperiodcentered\enspace\AHMdate\hfill
   \ifx\AHMdoi\@empty\else\href{https://doi.org/\AHMdoi}{doi:\AHMdoi}\enspace\textperiodcentered\enspace\fi
   \href{https://creativecommons.org/licenses/by/4.0/}{\AHMlicence}\par}%
  \vspace{1.4mm}{\color{ahmrule}\hrule height .4pt}%
  \vspace{12mm}%
  \begin{center}
    {\fontsize{17.28}{21.5}\selectfont\bfseries\AHMtitle\par}%
    \vspace{2.8mm}%
    {\fontsize{12}{15.2}\selectfont\itshape\AHMsubtitle\par}%
    \vspace{6.5mm}%
    {\normalsize\scshape\AHMauthor\par}%
    \vspace{1.4mm}%
    {\footnotesize\href{\AHMaffiliationurl}{\AHMaffiliation}\enspace\textperiodcentered\enspace
     \href{mailto:\AHMemail}{\AHMemail}\enspace\textperiodcentered\enspace\url{\AHMorcid}\par}%
  \end{center}
  \vspace{5.5mm}%
  {\leftskip .075\textwidth \rightskip .075\textwidth
   \fontsize{9.5}{12.4}\selectfont{\scshape Abstract.}\enspace\ignorespaces #1\par
   \vspace{2.4mm}%
   \footnotesize\textit{2020 Mathematics Subject Classification.}\enspace\AHMmsc.\par
   \vspace{.4mm}%
   \textit{Key words and phrases.}\enspace\AHMkeywords.\par}%
  \vspace{7mm}%
  \endgroup}

\newcounter{ahmpart}

\def\@secnumfont{\bfseries}
\def\ahm@needspace#1{\par\begingroup\setlength{\dimen@}{#1}\dimen@ii\pagegoal\advance\dimen@ii-\pagetotal
  \ifdim\dimen@>\dimen@ii\ifdim\dimen@ii>\z@\newpage\fi\fi\endgroup}
\def\section{\ahm@needspace{14\baselineskip}\@startsection{section}{1}{\z@}{1.75\linespacing\@plus.4\linespacing\@minus.2\linespacing}%
  {.7\linespacing}{\normalfont\fontsize{12.5}{15}\selectfont\bfseries\boldmath\raggedright}}
\def\subsection{\ahm@needspace{8\baselineskip}\@startsection{subsection}{2}{\z@}{1.15\linespacing\@plus.3\linespacing\@minus.1\linespacing}%
  {.4\linespacing}{\normalfont\normalsize\bfseries\boldmath\raggedright}}
\newcommand{\AHMkeep}[1]{\ahm@needspace{#1\baselineskip}}
\def\subsubsection{\@startsection{subsubsection}{3}{\z@}{.8\linespacing\@plus.3\linespacing}%
  {-.6em}{\normalfont\normalsize\itshape}}
\def\@pnumwidth{1.9em}
\newdimen\ahm@tocgap \ahm@tocgap=1.5em
\newcommand{\ahmtocpart}[2]{\hb@xt@4.6em{Part~#1.\hfil}#2}
\def\l@part#1#2{\addpenalty{-\@highpenalty}\addvspace{.9em\@plus.2em}%
  \begingroup\parindent\z@\leftskip4.6em\rightskip\@pnumwidth\@plus4em\advance\rightskip\ahm@tocgap
  \parfillskip-\rightskip\hyphenpenalty\@M
  \leavevmode\hskip-4.6em{\scshape #1}\nobreak\hskip\ahm@tocgap\@plus1fill\nobreak
  \hb@xt@\@pnumwidth{\hfil#2}\par\endgroup\nobreak\vskip.15em}
\def\@tocline#1#2#3#4#5#6#7{\ifnum#1>\c@tocdepth\else
  \par\addpenalty\@secpenalty\addvspace{#2}%
  \begingroup\hyphenpenalty\@M\@tempdima#4\relax
  \parindent\z@\leftskip#3\relax\advance\leftskip\@tempdima
  \rightskip\@pnumwidth\@plus4em\advance\rightskip\ahm@tocgap\parfillskip-\rightskip
  #5\leavevmode#6\nobreak\hskip\ahm@tocgap\@plus1fill\nobreak\hb@xt@\@pnumwidth{\hfil\normalfont#7}\par
  \endgroup\fi}
\def\l@section{\@tocline{1}{.3em\@plus.1em}{\z@}{2.1em}{}}
\def\l@subsection{\@tocline{2}{\z@}{2.1em}{3.1em}{}}
\def\l@subsubsection{\@tocline{3}{\z@}{5.2em}{\z@}{}}
\def\ahm@tocentry#1#2#3{\@ifempty{#2}{\hskip-\leftskip}{\@ifempty{#1}%
  {\hskip-\@tempdima\hb@xt@\@tempdima{#2.\hfil}}%
  {\hskip-\@tempdima\hb@xt@6.2em{#1~#2.\hfil}}}#3}
\def\tocsection{\ahm@tocentry}
\def\tocsubsection{\ahm@tocentry}
\def\tocsubsubsection{\ahm@tocentry}
\def\tocappendix{\ahm@tocentry}

\newtheoremstyle{ahmplain}{.9\baselineskip}{.9\baselineskip}{\itshape}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (\mdseries #3)}}
\newtheoremstyle{ahmdefinition}{.9\baselineskip}{.9\baselineskip}{\normalfont}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (\mdseries #3)}}
\newtheoremstyle{ahmremark}{.6\baselineskip}{.6\baselineskip}{\normalfont}{}{\itshape}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (#3)}}
\newcommand{\AHMsharedthm}[2]{\newaliascnt{#1}{theorem}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}}
\theoremstyle{ahmplain}
\newtheorem{theorem}{Theorem}[section]
\AHMsharedthm{proposition}{Proposition}
\AHMsharedthm{lemma}{Lemma}
\AHMsharedthm{corollary}{Corollary}
\AHMsharedthm{conjecture}{Conjecture}

\newtheorem*{theorem*}{Theorem}
\theoremstyle{ahmdefinition}
\AHMsharedthm{definition}{Definition}
\AHMsharedthm{hypothesis}{Hypothesis}
\AHMsharedthm{construction}{Construction}
\AHMsharedthm{problem}{Problem}
\theoremstyle{ahmremark}
\AHMsharedthm{remark}{Remark}
\AHMsharedthm{notation}{Notation}
\AHMsharedthm{example}{Example}
\AHMsharedthm{observation}{Observation}

\newwrite\ahm@lnk
\AtBeginDocument{\immediate\openout\ahm@lnk=\jobname.lnk\relax}
\def\ahm@laststmt{}\def\ahm@lastkind{}
\newcommand{\ahm@track}[2]{\AddToHook{env/#1/end}{\xdef\ahm@laststmt{\@currentlabel}\gdef\ahm@lastkind{#2}}}
\ahm@track{theorem}{Theorem}\ahm@track{proposition}{Proposition}\ahm@track{lemma}{Lemma}
\ahm@track{corollary}{Corollary}\ahm@track{mainthm}{Theorem}\ahm@track{definition}{Definition}
\ahm@track{hypothesis}{Hypothesis}\ahm@track{construction}{Construction}\ahm@track{remark}{Remark}
\ahm@track{conjecture}{Conjecture}
\newcommand{\lean}[2][]{\ifx\relax#1\relax
    \protected@write\ahm@lnk{}{\string\AHMleanrow{\ahm@lastkind}{\ahm@laststmt}{\thepage}{\detokenize{#2}}}%
  \else
    \protected@write\ahm@lnk{}{\string\AHMleanrowref{#1}{\thepage}{\detokenize{#2}}}%
  \fi\ignorespaces}
\newtoks\ahm@rows
\newread\ahm@in

\newcommand{\AHMleansummary}{\IfFileExists{generated/lean-summary.tex}{%
  \global\ahm@rows{}%
  \openin\ahm@in=generated/lean-summary.tex\relax
  \begingroup\endlinechar=-1
  \loop\unless\ifeof\ahm@in
    \read\ahm@in to\ahm@line
    \ifx\ahm@line\@empty\else\global\ahm@rows\expandafter{\the\expandafter\ahm@rows\ahm@line}\fi
  \repeat
  \endgroup\closein\ahm@in
  \begin{longtable}{@{}l >{\raggedright\arraybackslash}p{.27\textwidth} r r r >{\raggedright\arraybackslash}p{.36\textwidth}@{}}\toprule
  \S & Section & Page & Stat. & Decl. & Lean modules\\\midrule\endhead
  \the\ahm@rows\bottomrule\end{longtable}}{}}

\makeatother

\definecolor{ink}{HTML}{22384A}
\definecolor{lake}{HTML}{2E8794}
\definecolor{rust}{HTML}{C06C58}
\colorlet{ahlake}{lake}
\colorlet{ahrust}{rust}

\allowdisplaybreaks[2]

\newcommand{\Pow}{\mathcal P}

\newcommand{\D}{\mathcal D}

\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\Fix}{\operatorname{Fix}}

\newcommand{\rk}{\operatorname{rk}}

\newcommand{\res}{\operatorname{res}}

\newcommand{\one}{\mathbf 1}
\newcommand{\blank}{\varnothing}

\newcommand{\imp}{\Rightarrow}

\newcommand{\key}[1]{\par\smallskip\noindent\textit{#1.}\enspace}

\tikzset{every picture/.style={line width=.55pt,draw=black!80,font=\footnotesize,
    >={Stealth[length=3.4pt,width=2.7pt]}},
 box/.style={draw=black!80,rounded corners=2pt,line width=.55pt,inner sep=3pt,align=center,font=\footnotesize,fill=black!2},
 test/.style={box,draw=ahlake,fill=ahlake!6,line width=.6pt},warn/.style={box,draw=ahrust,fill=ahrust!5,line width=.6pt},
 go/.style={->,line width=.55pt,draw=black!80},
 back/.style={go,dashed,draw=ahrust},point/.style={circle,draw=black!80,line width=.55pt,fill=white,inner sep=2.2pt,minimum size=14pt,font=\footnotesize},
 note/.style={font=\scriptsize,align=center,fill=white,inner sep=1.4pt,draw=none,rounded corners=1pt}}

\newcommand{\reading}[2]{\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm]#2\end{tikzpicture}\caption{#1}\end{figure}}

\newcommand{\references}{\begingroup\bibliographystyle{aomplain}\bibliography{src/library}\endgroup}

\begin{document}
\AHMmaketitle{%
A proof records one route to a conclusion; it does not record what the investigation would have cost had the answer fallen otherwise. We give a finite theory of that missing record. Let $P$ be the ordered set of proper meet-irreducible models of a finite implicational theory. A maximal conservative extension of the theory by one predicate is specified by an unknown up-set $U\subseteq P$, and a point query at $p\in P$ asks whether $p\in U$. After any consistent transcript of answers, the surviving possibilities are in bijection with the up-sets of an induced residual order $R\subseteq P$, and this bijection extends to an isomorphism of the cubical complexes whose cells record simultaneous changes. The optimal worst-case number $d(R)$ of further queries therefore depends only on $R$ and satisfies the exact recursion $d(R)=1+\min_{p\in R}\max\{d(R\setminus\uparrow p),\,d(R\setminus\downarrow p)\}$, with $d(\blank)=0$. On $r$ disjoint four-point chains there are $5^r$ maximal extensions; each admits a certificate of at most $2r$ answers, whereas identification requires $3r$ queries in the worst case. Without maximality, at least $\binom{n+1}{\lceil n/2\rceil}$ interventions may be necessary on a Boolean base with $n\ge2$ letters, while $|L|-1$ always suffice for a lattice $L$ of old models, even when every consequence of every old premise is known. For finite deterministic systems we characterize the coarsest state partition preserving all future observations, with a distinguishing word as certificate. These results yield criteria by which an artificial investigator's choice of experiments, its decision to stop and its decision to forget can be challenged by proof.
}
\tableofcontents
\section{Introduction}\label{s:intro}
A proof records one way of reaching a conclusion. What would a mathematician have to supply to justify the choice of a question? Even in an investigation with only two possible answers, a successful proof may say nothing about what could have been learned had the answer gone the other way.

Part~I began with two theories which agree on old inputs and disagree on a new one. Part~II gives the investigator a budget, a choice of experiments and the power to change some of the rules governing its next investigation. We ask what it can learn and what would justify stopping. The problem is finite enough that an incorrect claim of autonomy can sometimes be disproved by supplying two short lists of subsets.

We use \emph{the mathematics of mathematics} for the study of such decisions. Suppose an artificial investigator chooses its own next question. To assess that choice one must know what the investigator could have asked, which answers were still possible, and what it would have been obliged to do after each answer. A proof of an optimal first move is therefore a statement about a family of unrealized histories. A log of the successful run gives only one member of that family.
This is the second of the three questions stated in the introduction to Part~I. Part~I asked how a language acquires a new primitive and what must be named before every later definition can be built by conjunction. Here the investigator is placed inside the theory: the possible extensions classified in Part~I become the states of a decision problem, an experiment is priced, and the record of past answers is tested for whether it can support the next decision. Part~III will remove the one premise still granted to this investigator, namely that the language of the comparison is shared with others.

\subsection{The choice of experiment}
The joint certification of Alp\"oge's proof of the Riemann hypothesis \cite{fro} and independent checks of the OpenAI formalization for Dedekind zeta functions \cite{erh,rubinstein} illustrate the power of an independently specified target. Part I examines the comparison of formal statements. Here we ask what it would take for the investigator to discover a missing comparison. In the example of Part I, even a perfect predictor of all consequences of old premises has no evidence for choosing between two possible uses of the new letter. The investigator can exhibit this failure by producing the two rival theories, then propose an experiment on which their answers differ.

The investigator chooses the class of rivals and the allowed experiments, then decides when the evidence warrants stopping. The first two choices govern what the third can mean. We shall exhibit how the cost can rise from linear to exponential when the class of rivals and the permitted experiments change, although the more expensive experiment can return a whole model at once. We shall also ask when two histories that justify the same decision today permit different decisions after a record is withdrawn.

\subsection{An overview of the results}
Let $P$ be the proper meet-irreducibles of a finite lattice of models. A maximal conservative addition of a single letter is specified by an unknown up-set $U$ of $P$. The experiment at $p$ returns the bit $[p\in U]$. After a consistent record of positive answers $Y$ and negative answers $N$, the order of unresolved points is
\begin{equation}\label{e:residualintro}
                       R=P\setminus(\uparrow Y\cup\downarrow N).
\end{equation}
There is a canonical bijection between completions and up-sets of $R$. Hence the minimum worst-case number of further queries obeys
\begin{equation}\label{e:dintro}
 d(R)=1+\min_{p\in R}\max\{d(R\setminus\uparrow p),
                                 d(R\setminus\downarrow p)\}
\end{equation}
for nonempty $R$, and $d(\blank)=0$. The residual order therefore determines the cost of discovery. For a proposed answer $U$, the minimal positive and maximal negative points instead determine the cost of certification. These costs can be very different.

When maximality is withdrawn, a second level of uncertainty appears. After all old-input experiments have been performed, a set $A$ of old models is known and an intersection-closed family $B$ remains unknown. The relevant experiments now have $h$ among their premises. In the case $A=L$, where $L$ is the lattice of old models and no old premise entails $h$, querying every proper model suffices. On a Boolean base with $n\ge2$ letters the cost can be bounded below by two adjacent middle levels, of order at least $2^n/(n+1)$. Under maximality only $n$ membership tests are required on that same base. The two costs refer to different populations of theories on the same base. The more expensive search allows each intervention to return an entire model.

Finally, when the observer is allowed to change its rules, the equivalence induced by answers to present questions can fail to support the next move. We construct the coarsest equivalence preserving every possible future observation for a finite deterministic system. A distinguishing word is a finite object which can be checked against the two candidate histories. We also give a finite example in which a change of the testing policy creates a cycle. No principle of convergence is built into the idea of recursive research.

\reading{The three identification problems. A theory, a test and a rule for choosing tests have different certificates of failure.}{
\node[box,text width=3.3cm,minimum height=1.0cm](a) at (0,3.6){candidate theory\\$U\subseteq P$};
\node[test,text width=3.3cm,minimum height=1.0cm](b) at (5.7,3.6){separating row\\$p\in U\triangle U'$};
\node[box,text width=3.3cm,minimum height=1.0cm](c) at (0,1.8){candidate language\\old inputs only};
\node[test,text width=3.3cm,minimum height=1.0cm](d) at (5.7,1.8){intervention\\$X\cup\{h\}$};
\node[box,text width=3.3cm,minimum height=1.0cm](e) at (0,0){candidate policy\\state quotient};
\node[test,text width=3.3cm,minimum height=1.0cm](f) at (5.7,0){distinguishing word\\$a_1\cdots a_r$};
\foreach \x/\y in {a/b,c/d,e/f}{\draw[go](\x)--node[note,above]{challenge}(\y);}
\draw[back](a)--(c);
\draw[back](c)--(e);
}

\section{From mathematical being to mathematical becoming}\label{s:become}
\subsection{The point of intervention}
Given an unfamiliar definition a natural first question is how to prove it applies. A second is what one can infer from it. A third is whether introducing the definition changes the questions someone will be able to ask next. The first two relate a proposed concept to the current language. The third asks how the concept participates in the production of its successors.

Let $V$ be a finite alphabet and $c$ a closure on $\Pow(V)$, that is, an extensive, increasing, idempotent map. Its models form $L=\Fix c$ with meet intersection and join closure of union. For $W=V\sqcup H$, a closure $d$ on $W$ is conservative over $c$ when $d(X)\cap V=c(X)$ for all $X\subseteq V$. The restriction to old inputs in this equality is crucial. A new premise can have new old consequences without violating it.

\begin{definition}
An experiment on a class $\Omega$ of candidate theories is a function $q:\Omega\to A_q$. A transcript is a list $(q_i,a_i)_{1\le i\le m}$. It has compatible set
\[
                \Omega_t=\{s\in\Omega:q_i(s)=a_i\text{ for all }i\}.
\]
An experiment is informative at $t$ if it takes at least two values on $\Omega_t$. A deterministic policy chooses an experiment or a terminal output as a function of the transcript.
\end{definition}

An experiment in this sense leaves the candidate unchanged. Supplying a premise to a closure is such an experiment. Adjoining that premise as a permanent axiom changes the candidate. Keeping these two operations separate permits genuine reasoning about counterfactual uses of a concept.

\subsection{A reconstruction of the finite base}
For clarity we record the part of Part~I needed below. A proper old model $p$ is meet-irreducible if it is not the intersection of two strictly larger models. Let $P$ be the order of these $p$. Each $F\in L$ is the intersection of the $p$ above it, by downwards induction from the top. An empty intersection is always the top of the specified alphabet.

For a single new letter $h$ and an up-set $U\subseteq P$, set
\[
 m_p=\begin{cases}
       p\sqcup\{h\}&p\in U,\\
       p&p\notin U.
      \end{cases}
\]
The models generated by intersections of the $m_p$ define $d_U$. Projection gives $L$. A lift of $p$ must include $m_p$ among its factors by irreducibility and all other factors contain $m_p$ by monotonicity. Thus the lift is unique. A conservative strengthening cannot remove any of these generators. Conversely the least lifts $d(p)$ of any conservative extension determine an up-set and the intersections of those lifts form a conservative subfamily. Maximality forces equality. This proves the correspondence of Part I, Theorem 2.7, directly.

The experiment
\begin{equation}\label{e:query}
                q_p(d)=[h\in d(p)]
\end{equation}
therefore reads a single bit of $U$. In writing $p$ as an argument of the closure we mean the old set of letters underlying that model. This input can be large. Our initial cost counts queries, leaving the cost of preparing $p$ for Section~\ref{s:eval}.

\subsection{A hierarchy with specified witnesses}
We distinguish five levels by the question posed to a critic. At the level of \emph{being}, the critic asks whether an alleged object belongs to its stated class. At the level of \emph{becoming}, the critic asks for an arrow or sequence producing it. At the level of \emph{generativity}, a rule must produce objects uniformly over a class of inputs. For \emph{meta-generativity} the output of an operation is itself such a rule. At the level of \emph{self-generativity}, the rule becomes available to the process which proposed it.

For example $U$ is an object. A sequence of experiments determining $U$ is a history. A policy guaranteed to identify every up-set is a generation rule for histories. An optimization procedure sending $P$ to a policy is an operation producing a rule. A procedure which uses a failed prediction about its own policy to replace that policy adds a feedback condition. The last requirement can be written explicitly. Let $K$ be a space of policies and $e$ a piece of evidence. A proposed revision
\[
                    \Psi:K\times E\to K
\]
participates in the process when $\pi_{i+1}=\Psi(\pi_i,e_i)$ and actions at stage $i+1$ are selected by $\pi_{i+1}$. Merely logging an alternative policy has no such effect.

\begin{example}[A change which is invisible until it is used]
On $P=\{p<q\}$ the up-sets are $\blank,\{q\},P$. A policy asking $p$ first terminates in one query for $P$, and a policy asking $q$ first terminates in one query for $\blank$. Both have worst-case cost two. If the evidence is a sequence of empty targets, replacing the first policy with the second can be advantageous for a repetition of those targets. If the next targets are all $P$, the same change is disadvantageous. A rule for policy improvement requires a criterion and a class of future inputs.
\end{example}

\subsection{The impossibility of free information}
\begin{proposition}[Indistinguishability]\label{p:ind}
If $s,s'$ have the same value under every experiment allowed at every transcript common to them, a terminating deterministic policy gives the same output on both. For a randomized policy using independent internal randomness, the distributions of the outputs on these candidates agree under the same hypothesis for each realization of the randomness.
\end{proposition}
\begin{proof}
The empty transcript is common. Given a common transcript the deterministic policy stops with the same output or asks the same question. The answers agree by hypothesis. Induction proves the result. In the randomized case use the same sequence of random choices in the two runs and apply the deterministic argument conditionally.
\end{proof}
If the required outputs are different, the sum of the probabilities of correct identification on $s$ and $s'$ is at most one. Indeed the two correct outputs define disjoint events under their common distribution. One of the two success probabilities is at most $1/2$. The difficulty is informational, and cannot be removed by increasing the sophistication of the policy.

This point will matter for the architecture proposed later. A system can be granted extensive freedom to search and still have no means of recognizing that two concepts are different. The first act of mathematical agency in such a situation may be the proposal of an additional admissible question.

\section{Foundations as objects of comparison}\label{s:meta}
\subsection{The relation which an interpretation must preserve}
When two foundations are compared, one can ask whether a sentence is expressible, whether its proof transports, whether its countermodels transport, or whether the construction extracted from its proof is preserved. A positive answer to one of these questions does not supply the others. The institutional description of logic \cite{inst} makes the distinction between translation of sentences and reduction of models explicit.

Fix a fragment of judgements $\Gamma$ in a source calculus $T$. A translation into $S$ assigns $\varphi^\tau$ to each $\varphi\in\Gamma$, including its context. Sound transport on the fragment means
\[
                T\vdash\varphi\quad\Longrightarrow\quad
                                S\vdash\varphi^\tau .
\]
Reflection is the converse. If the intended evidence is a derivation one may require an actual function between derivation sets. A still stronger request is a uniform transformation preserving substitution in contexts. We first calculate all of these distinctions in a positive propositional fragment.

\subsection{Interpretation by finite products of evidence}
Consider the language of rules $A\imp b$ on $V$. Introduce one type $D_x$ per letter, an indexed product $\prod_{x\in A}D_x$ for every body, and one operation
\begin{equation}
               f_r:\left(\prod_{x\in A}D_x\right)\longrightarrow D_b
                   \qquad (r=(A\imp b)\in R).
\end{equation}
An empty product is terminal. Fix an ordering of the alphabet to implement each product as a tuple. A term from an input $X$ is built from projections, tuple formation and application of these operations, with composition by substitution. The target $b$ is a single type.

\begin{theorem}[Three equivalent tests]\label{t:term}
For $X\subseteq V$ and $b\in V$, the following conditions are equivalent.
\begin{enumerate}
\item There is a rule derivation of $b$ from $X$.
\item There is a term from $\prod_{x\in X}D_x$ to $D_b$ in the indicated fragment.
\item For every interpretation by sets and total operations, inhabitation of all input sets implies inhabitation of $D_b$.
\end{enumerate}
It suffices in the last condition to test only empty sets and singleton sets.
\end{theorem}
\begin{proof}
A premise is interpreted by projection. A rule application first assembles the terms for its premises and then applies $f_r$. This includes a constant in the empty case. Evaluating the resulting term at a tuple of input values gives an output. Only finitely many choices are needed to assemble the tuple.

If there is no derivation, let $F$ be the least model containing $X$, obtained by finite iteration of the rule operator. Set $D_x$ to a singleton for $x\in F$ and to the empty set otherwise. A rule with inhabited input has its head in $F$ and admits a unique operation. If a premise type is empty, the resulting product is empty and admits a unique function into any set. These operations realize all rules. The input tuple exists and $D_b$ is empty, contradicting (3) even on the restricted class.
\end{proof}
A product over no indices is inhabited, whereas a product with an empty factor is empty. Interchanging these conventions would invalidate the proof for nullary rules. Such small boundary cases are natural targets for independent testing of an automated translator.

\subsection{What is forgotten by interpreting a proof as a proposition}
Let $R$ have rules $a\imp b$, $a\imp c$, $b\imp d$, $c\imp d$. The two paths give terms
\[
                f_{bd}f_{ab},\qquad f_{cd}f_{ac}.
\]
Take $D_a,D_b,D_c$ to be singletons and $D_d=\{0,1\}$. Let $f_{bd}$ have constant value zero and $f_{cd}$ constant value one. The composite terms are different functions. Every subterminal interpretation identifies them whenever both exist. Thus subterminal interpretations suffice for testing existence and fail for testing equality of constructions.

\begin{proposition}[Separation of distinct trees]\label{p:tree}
For two different finite ordered derivation trees with the same input and target, where leaves and rule symbols are labelled, there is a finite interpretation by sets and operations separating their values. We use the freely generated term language, without imposed equations between rule symbols.
\end{proposition}
\begin{proof}
For each type $x$ take the set of all distinct subtrees of that type occurring in the two given trees, with one additional failure element of that type. Assign to each input variable its labelled one-leaf tree if present, and the failure element otherwise. Define a rule operation to return the tree obtained by joining the supplied subtrees under that rule if the result is one of the stored trees, and the failure element in every other case. In particular this is total. Induction on subtrees shows that each displayed tree evaluates to itself, hence the roots differ as stored trees.
\end{proof}
For terms with sharing, unfolding can turn different graphs into the same tree. The proposition is about trees. Testing graph complexity requires a different semantics. This seemingly minor issue becomes important when a proposal to shorten proofs is checked after erasing all sharing.

\reading{Two levels of interpretation. The lower path reflects existence but can identify different inhabitants. The upper path admits a finite separating model for distinct free trees.}{
\node[box,text width=3.1cm,minimum height=1.0cm](a) at (0,0){rule trees\\$t_1,t_2$};
\node[box,text width=3.1cm,minimum height=1.0cm](b) at (3.6,1.65){product terms\\$f_1,f_2$};
\node[test,text width=3.1cm,minimum height=1.0cm](c) at (7.3,1.65){finite sets\\$f_1(x)\ne f_2(x)$};
\node[box,text width=3.1cm,minimum height=1.0cm](d) at (3.6,-1.65){inhabitation\\$X\vdash b$};
\node[warn,text width=3.1cm,minimum height=1.0cm](e) at (7.3,-1.65){truth values\\$1=1$};
\draw[go](a)--(b);\draw[go](b)--(c);\draw[go](a)--(d);
\draw[go](d)--(e);\draw[back](b)--node[note,right]{forget terms}(d);
}

\subsection{Substitution as a test of uniformity}
For each $x\in X$ let $s_x$ be a derivation from an input $Y$ of $x$. If $t$ derives $b$ from $X$, substitute $s_x$ at each leaf of type $x$, denoting the result $t[s]$. The translation to terms has the exact property
\begin{equation}\label{e:sub}
              [\![ t[s]]\!]=
              [\![ t]\!]\circ
                 \langle[\![ s_x]\!]\rangle_{x\in X}.
\end{equation}
Here $[\![-]\!]$ denotes the interpretation in any product model, with projections for input leaves. Induction on $t$ proves the equality. At an internal node, composition of a tuple with a common arrow is the tuple of the composites. This is precisely where cartesian structure enters.

Now imagine that a translator supplies an arbitrary valid term for each provable judgement. It may fail~\eqref{e:sub}. In the diamond above choose the path through $c$ for the direct translation of $a\vdash d$, the edge to $b$ for $a\vdash b$, and the edge from $b$ for $b\vdash d$. The chosen direct answer differs from the answer obtained by substitution in the separating interpretation. An existence-preserving oracle need not be a translator of proofs compatible with use of a lemma.

\subsection{A definitional extension and its elimination}
Choose $A\subseteq V$ and a fresh letter $h$. Adjoin
\begin{equation}\label{e:def}
             A\imp h,\qquad \{h\}\imp a\quad(a\in A).
\end{equation}
Every model $F$ has a unique lift, adding $h$ exactly when $A\subseteq F$. In the term interpretation the analogue is to put $D_h=\prod_{a\in A}D_a$ and choose pairing and projections for the new operations. Then a proof of an old statement can be translated back without $h$.

\begin{proposition}[Elimination with sharing]\label{p:elim}
An old conclusion derived from old inputs in the extension~\eqref{e:def} has an old derivation. If the given proof is a directed acyclic graph with $s$ rule nodes, the new graph can be chosen with at most $s$ old rule nodes, allowing arbitrary reuse of proved letters.
\end{proposition}
\begin{proof}
Process nodes in a topological order. Store a pointer to an old proof for an old letter and a tuple of pointers, one for each $a\in A$, for $h$. At an introduction of $h$, collect the pointers. At an elimination of $h$, use the appropriate projection. For an old rule append an instance using the stored pointers. This needs at most one rule per old node. No new node with head $h$ is needed. If $A$ is empty the stored tuple has no entries and no elimination is required.
\end{proof}
This bound counts rule nodes and excludes the cost of storing pointer arrays. In a tree measure a shared subargument can reappear many times. Also, introducing $h$ as an independent primitive with an operation other than pairing does not make pairing followed by projection an equality of the corresponding functions. Such equations belong to the stronger product interpretation.

\subsection{Moving between foundations}
Set theory supplies an external interpretation of the finite products. A dependent type theory can internalize the same construction with a family indexed by the finite alphabet. In a category with finite products equation~\eqref{e:sub} is expressed by its universal property \cite{cat}. To infer facts about truth using arbitrary objects one needs a definition of inhabitation. Global points may be too coarse.

For example let a nontrivial finite group $G$ act on itself by left translation. In the category of $G$-sets, a global point of the regular action is a fixed element, of which there are none. The underlying set is inhabited. The arrow to the terminal $G$-set is surjective on underlying sets and epic, since equality after precomposition can be tested on all elements. It has no equivariant section. Thus existence expressed by an epimorphism to the terminal object differs from a chosen global witness. A migration of mathematical libraries must choose which assertion the source proof actually delivers.

The setting of sheaves and higher topoi \cite{stacks,htt} gives further notions of locality. In univalent foundations \cite{hott}, an equivalence of types can give a path in a universe. That axiom leaves the distinction between a selected inhabitant and a mere assertion of inhabitation meaningful. In particular it cannot select a fixed point of the regular action. A formal comparison of ZFC, Martin-L\"of type theory, a univalent universe and a topos would need to specify considerably more than the finite interpretation we have given.

\subsection{Relative consistency is a separate assertion}
Let $T,S$ be recursively presented calculi with designated contradictions $\bot_T,\bot_S$ and proof predicates checked in a metatheory $B$. Suppose $B$ proves the totality of a syntactic transformation $r$ and
\[
 B\vdash\forall p\,
   \big(\operatorname{Prf}_S(p,\bot_S)\to
              \operatorname{Prf}_T(r(p),\bot_T)\big).
\]
By quantifier logic $B$ proves $\operatorname{Con}(T)\to\operatorname{Con}(S)$ for the corresponding proof predicates. This is the exact inference. The premise that $r$ is total and correct has to be justified in $B$.

If $T$ is a sufficiently strong consistent effectively axiomatized theory with the usual provability predicate, the second incompleteness theorem limits what it can prove about its own consistency \cite{goedel}. A policy in which every proposed foundation is certified by an assertion in the very language just proposed would ignore this issue. A more modest architecture can keep relative results as arrows labelled by their metatheories. Composing two arrows then requires a common place in which both correctness arguments can be used. This is the first logical constraint on self-revision in Part~II.

\section{The geometry of mathematical possibilities}\label{s:geom}
\subsection{Points, moves and simultaneous moves}
The word geometry earns its place here through a local question. Given two elementary changes to a theory, can one carry them out in either order while remaining among the admissible theories? If they can be made simultaneously, which larger families of changes admit the same freedom? A set of possible theories cannot answer these questions until one specifies a notion of adjacency.

Let $P$ be a finite poset. We write $\mathcal I(P)$ for the down-sets, including the empty set. Complements identify them with the up-sets in the preceding section with order reversed. A point $I$ represents the absence of the new letter at the tests in $I$. For an ideal $I$ let
\[
             A(I)=\min(P\setminus I),\qquad B(I)=\max I.
\]
A point in $A(I)$ can be added and one in $B(I)$ can be removed. Conversely these are all legal changes of a single bit, since adding a point requires all smaller ones and removing it requires the absence of all larger ones.

\begin{definition}
The cubical complex $K(P)$ is the union in $[0,1]^P$ of cubes
\begin{equation}\label{e:cube}
       C(I,S)=\{\one_I+\textstyle\sum_{p\in S}t_p e_p:
                        0\le t_p\le1\},\qquad S\subseteq A(I).
\end{equation}
Here $e_p$ is the coordinate vector and $\one_I$ the characteristic vector. Faces carry the induced coordinates. Intermediate points record simultaneous changes and have no additional status as theories with fractional truth values.
\end{definition}
Every vertex of the cube is an ideal because every subset of $S$ can be adjoined. A face fixes some of the free coordinates at zero or one and is another cube of the indicated form. Intersections are empty or common faces as these are coordinate faces of one ambient cube. This verifies the gluing required by the definition.

\begin{theorem}[Local and global dimensions]\label{t:cube}
The largest dimension of a cube based at $I$ as in~\eqref{e:cube} is $|A(I)|$. The dimension of $K(P)$ is the width of $P$, the largest size of an antichain. Its number of $k$-cells is
\begin{equation}\label{e:poly}
              f_k(P)=\sum_{I\in\mathcal I(P)}\binom{|A(I)|}{k}.
\end{equation}
\end{theorem}
\begin{proof}
The first assertion follows from the definition. The set $A(I)$ is an antichain. Conversely for an antichain $S$ take $I=(\downarrow S)\setminus S$. Any point strictly below a member of $S$ belongs to $I$, and $I$ is downward closed by incomparability. Thus $S\subseteq A(I)$. For the count each cube has a unique minimal vertex and free coordinate set.
\end{proof}

\begin{example}[One prerequisite and two consequences]
Take $p<q$ and $p<r$ with no comparison of $q$ and $r$. The ideals are $\blank,p,pq,pr,pqr$, with letters now denoting subsets by juxtaposition. There is an edge from $\blank$ to $p$ and a square at $p$. The cell numbers are $(5,5,1)$. Adding $q$ and adding $r$ commute after $p$ is present. Neither is permitted before it.
\end{example}
\reading{The order of tests and the complex of possible changes. A single edge controls access to a square of commuting operations.}{
\node[point](p) at (0,0){$p$};
\node[point](q) at (-.9,1.75){$q$};\node[point](r) at (.9,1.75){$r$};
\draw[ink](q)--(p)--(r);
\fill[lake!9](4,0)rectangle(7,2.4);
\foreach \x/\y/\n/\l in {2.3/0/a/{\blank},4/0/b/p,7/0/c/pq,4/2.4/d/pr,7/2.4/e/pqr}{
\node[point](\n) at (\x,\y){$\l$};}
\foreach \x/\y in {a/b,b/c,b/d,c/e,d/e}{\draw[go](\x)--(\y);}
\node[note,text=lake] at (5.5,1.2){$q$ and $r$};
}

\subsection{Distances and intervals}
Give the edges unit length, forgetting orientation when measuring distance. Let $\triangle$ denote symmetric difference.
\begin{theorem}[Shortest paths and the median]\label{t:median}
The distance between two vertices $I,J$ is $|I\triangle J|$. An ideal $H$ lies on some shortest path between them exactly when
\[
                      I\cap J\subseteq H\subseteq I\cup J.
\]
Three vertices $I,J,K$ have a unique common vertex on their three pairwise intervals, namely
\begin{equation}
          (I\cap J)\cup(I\cap K)\cup(J\cap K).
\end{equation}
\end{theorem}
\begin{proof}
Each unequal bit must be changed. Remove maximal elements of $I\setminus J$ successively. Such an element is maximal in the current ideal, since any larger member of $J$ would force it into $J$. This reaches $I\cap J$. Reversing the same procedure for $J$ gives a path of the claimed length. Equality in the triangle inequality through $H$ is coordinatewise equality for the binary distance. It requires every common bit of $I,J$ to stay fixed. For three binary values a common choice on all three intervals is forced to be the majority bit. Its support is the displayed ideal.
\end{proof}
The median has a possible use in a research system. Three investigators who return valid up-sets can be combined by pointwise majority, with a guarantee of validity. The construction minimizes the sum of distances by minimizing in each coordinate. There is no guarantee of correctness about the hidden target if the investigators share a systematic error. Geometric consistency and inferential justification are distinct.

\subsection{The residual space of an experiment}
For positive responses $Y$ and negative responses $N$ to~\eqref{e:query}, let
\[
              C=\uparrow Y,\qquad D=\downarrow N .
\]
The unknown ideal $I=P\setminus U$ must contain $D$ and miss $C$.
\begin{theorem}[Residual order]\label{t:res}
The data are consistent if and only if $C\cap D=\blank$. In that case the interval of consistent ideals is
\[
                   [D,P\setminus C]\ \simeq\ \mathcal I(R),
                   \qquad R=P\setminus(C\cup D).
\]
The identification is an isometry on vertices and extends to an isomorphism of cubical complexes between $K(R)$ and the subcomplex obtained by fixing all observed and forced coordinates.
\end{theorem}
\begin{proof}
Necessity is immediate. For sufficiency take $I=D$. A compatible ideal gives the ideal $I\setminus D$ in $R$. Conversely, for an ideal $J$ in the induced order on $R$, take $D\cup J$. A point below a member of $J$ cannot be in $C$, since $C$ is upward closed. It is therefore either in $D$ or in $J$, as required. These maps are inverse.

The fixed bits contribute nothing to symmetric differences. For a free element of $R$ to be addable, all smaller points of $R$ must already be present. Its smaller points outside $R$ are necessarily in $D$. Thus the available cubes correspond exactly under the indicated maps.
\end{proof}

\begin{corollary}\label{auto:II:1}
Two consistent transcripts with the same forced positive and negative sets admit exactly the same continuations of membership tests. A further membership answer reduces $R$ by deleting an up-set or a down-set generated by one point of $R$, unless the answer is forced already.
\end{corollary}
\begin{proof}
The compatible sets coincide by Theorem~\ref{t:res}. A positive answer at $p$ forces its up-set and a negative one its down-set. Intersect the resulting deletion with the former residual order.
\end{proof}

\subsection{Contractibility and its limitations}
For this geometry the global topology alone tells surprisingly little about autonomy.
\begin{theorem}\label{t:contract}
The space $K(P)$ is contractible. Every consistent residual subcomplex is contractible as well.
\end{theorem}
\begin{proof}
Choose a maximal $p\in P$. Deform the coordinate $x_p$ to $(1-t)x_p$ for $0\le t\le1$, fixing all others. On a cube where $p$ is free this stays in that cube. If $p$ is fixed at zero there is nothing to prove. If it is fixed at one, remove $p$ from the minimal ideal $I$. The result is an ideal since $p$ is maximal. The formerly free elements cannot lie above $p$ by maximality, or below it since they were absent. Hence they remain addable, and $p$ itself is addable. The deformation stays in the enlarged cube. This is a strong deformation retraction onto the subcomplex with $p$ fixed at zero, which is $K(P\setminus\{p\})$. Induction ends at a point. Apply Theorem~\ref{t:res} to the residual case.
\end{proof}

A direct numerical consequence is
\[
       \sum_k(-1)^k f_k(P)
         =\sum_{I\in\mathcal I(P)}(1-1)^{|A(I)|}=1 ,
\]
since only the full ideal has no addable element. The same Euler characteristic occurs for a chain and an antichain of a thousand points. Their dimensions, and the costs of learning their points, differ markedly. A successful geometry of possibilities has to remember the admissible experiments.

\subsection{Compatibility at a vertex}
The link of a vertex has one direction for each available elementary toggle. A set of directions spans a simplex precisely when a cube contains those directions at the vertex. In our complex there is a precise pairwise criterion.
\begin{proposition}\label{p:link}
At $I$, a set of toggles is jointly realizable in a cube if and only if every pair is. The obstructing pairs are exactly removal of $b\in B(I)$ and addition of $a\in A(I)$ with $b<a$.
\end{proposition}
\begin{proof}
In such a pair the proposed vertex containing $a$ and missing $b$ is invalid. No two additions obstruct one another and no two removals obstruct one another. If no forbidden pair occurs, remove all proposed maximal members $B'$ first. Every proposed addition still has all its predecessors, as none was removed. Each member of $B'$ is itself now addable, since the others were incomparable. The cube based at $I\setminus B'$ with these two sets of free directions includes all required toggles.
\end{proof}
This is a local rule of reconstruction. In a more general theory a triple of proposals might be inconsistent although all its pairs pass. For instance the family of subsets of $\{1,2,3\}$ of size at most two has precisely this property when the proposals are to include individual elements. That family is outside our ideal model of independent choices. Pairwise tests cannot be used there as a complete compatibility check.

\subsection{A local deformation problem with a genuine obstruction}
There is a useful comparison with the deformation of an algebraic equation. Let $k$ be a field, $R_j=k[t]/(t^{j+1})$, and consider the equation $xy=0$ at the origin. A first-order deformation is a pair $(at,bt)$ over $R_1$ with arbitrary $a,b$. A lift over $R_2$ must have the form
\[
                  x=at+ct^2,\qquad y=bt+dt^2.
\]
The product in $R_2$ is $ab\,t^2$. Hence the obstruction is $ab$ and it vanishes exactly when the first-order direction lies on one of the two axes. In that case $c,d$ are arbitrary for a lift to this order. Each individual coordinate direction lifts through every order. Their sum need not even lift once.

For equations $f=(f_1,\ldots,f_s)$ on $k^n$ with $f(0)=0$, write $J$ for the linear term and $Q$ for the homogeneous quadratic term. Substitution in $R_2$ gives
\[
                   f(tv+t^2w)=tJv+t^2(Jw+Q(v)).
\]
The first-order space is $\ker J$ and the obstruction to lifting $v$ lies in $\operatorname{coker}J$, represented by $Q(v)$. When nonempty, the set of choices of $w$ is a translate of $\ker J$. No division by two is needed, so the calculation also applies in characteristic two.

These formulas illustrate why derived deformation theory distinguishes tangent directions, obstruction groups and automorphisms \cite{dag}. Spectral approaches \cite{sag} require further structure, and higher moduli problems require coherent comparisons \cite{htt}. We have proved a cubical and a polynomial calculation. A common deformation theory for them would require a specified functor on test objects and a comparison of its lifting problems. The coincidence of a vocabulary of obstructions supplies neither.

\subsection{A moduli problem with symmetry}
Let $G$ act on $P$ by order automorphisms. It acts on the ideals and the cubes. Retaining arrows $I\to gI$ labelled by $g$ gives an action groupoid. A point of its set of orbits forgets the stabilizer $G_I$. When $P$ is an antichain of $n$ elements and $G$ the symmetric group, there are $n+1$ orbits. The stabilizer at a $k$-element ideal has order $k!(n-k)!$. Hence
\[
 \sum_{[I]}\frac1{|G_I|}=\sum_{k=0}^n\frac1{k!(n-k)!}
                            =\frac{2^n}{n!}.
\]
This quantity is the groupoid cardinality, with weights inverse to automorphism orders. A uniform choice of a labelled ideal projects to weights proportional to these terms. A uniform choice among the $n+1$ sizes gives another distribution. Which measure belongs in an empirical evaluation depends on how examples were obtained. The geometry does not decide this sampling question.

\section{Logic as a system of generation}\label{s:logic}
\subsection{A calculus for the unanswered part}
Regard the intended assertion at $p$ as a judgement $+p$ and its denial as $-p$. For each comparison $p\le q$ introduce the two rules
\begin{equation}\label{e:polar}
         \frac{+p}{+q},\qquad \frac{-q}{-p}.
\end{equation}
From opposite judgements at the same point infer a distinguished conflict symbol $\bot$. In this calculus we do not add an arbitrary conclusion from conflict. A conflicting transcript is returned to its source for diagnosis.
\begin{theorem}[Exactness of propagation]\label{t:polar}
The calculus derives $\bot$ exactly on inconsistent transcripts. For a consistent transcript it derives $+p$ exactly when every compatible up-set contains $p$ and $-p$ exactly when none contains $p$. Every conflict has a witness consisting of one original positive answer and one original negative answer.
\end{theorem}
\begin{proof}
The positive consequences are $\uparrow Y$ and the negative ones $\downarrow N$. A conflict is equivalent to some $y\in Y$, $n\in N$ with $y\le n$, which is impossible in an up-set respecting both answers. In the absence of conflict the two up-sets
\[
                         U_-=\uparrow Y,\qquad U_+=P\setminus\downarrow N
\]
are compatible and bracket every possible answer. A point in their difference has both truth values among compatible solutions, proving completeness. The pair $y,n$ witnesses any conflict.
\end{proof}
If the order is supplied by a directed acyclic graph of generating comparisons, a witness also needs a path from $y$ to $n$. Its length can be as large as $|P|-1$. The two-answer bound counts observations and says nothing about the length of an explanation in a sparse presentation.

\subsection{The legitimacy of inventing a rule}
On a consistent transcript a proposed rule
\[
                  \bigwedge_{a\in A}+a\quad\Longrightarrow\quad+b
\]
is valid if it holds in every compatible up-set. This is a semantic contract. The next proposition gives the complete condition.
\begin{proposition}\label{p:newrule}
The rule is valid exactly when
\begin{equation}\label{e:criterion}
       A\cap\downarrow N\ne\blank
          \quad\text{or}\quad b\in\uparrow(Y\cup A).
\end{equation}
In the first case its premise cannot be realized in any compatible up-set. In the second case propagation suffices when the premise is asserted. If both tests fail, $\uparrow(Y\cup A)$ is a countermodel.
\end{proposition}
\begin{proof}
Incompatibility of any premise with the forced negatives rules out a realization. Otherwise the upward closure of $Y\cup A$ avoids $N$ and is the least compatible up-set containing $A$. Its membership at $b$ decides the assertion.
\end{proof}
The first disjunct is a warning about research by automatic rule discovery. A policy rewarded for producing valid conditionals can obtain perfect precision by choosing impossible hypotheses. If a system proposes that a rule is useful on the current population, a separate inhabitance condition should be specified. For the displayed rule a single compatible up-set containing $A$ is the appropriate witness.

\subsection{A genuinely stronger calculus}
Allow new background rules $A\imp b$ on the points of $P$ themselves. This is a second-level use of the Horn language. A candidate is now an up-set satisfying $\Sigma$, the set of such rules. Include all order implications in $\Sigma$. Denote by $k_\Sigma$ the closure on $\Pow(P)$ computed by forward chaining.
\begin{theorem}[Positive and negative tests]\label{t:extended}
A transcript $Y,N$ is consistent for $\Sigma$ exactly when $k_\Sigma(Y)\cap N=\blank$. In that case the forced positives are $k_\Sigma(Y)$ and the forced negatives are
\begin{equation}\label{e:failed}
              \{p:k_\Sigma(Y\cup\{p\})\cap N\ne\blank\}.
\end{equation}
\end{theorem}
\begin{proof}
Any compatible model contains $k_\Sigma(Y)$, which itself is compatible precisely in the stated case. A model additionally containing $p$ must contain $k_\Sigma(Y\cup\{p\})$ and the latter again suffices if it avoids $N$. This proves all three assertions.
\end{proof}
Positive saturation and the negative test are independently needed. With independent $p,q,r$, a single rule $p,q\imp r$ and $N=\{r\}$, neither $p$ nor $q$ is forced negative. Yet there is no model containing both. The residual points cannot be treated as an antichain of independent bits.

\begin{proposition}[Exactly when order propagation suffices]\label{p:unary}
Let $\D$ be the models of a positive finite rule system on $P$. Put $K=\bigcap\D$. The following are equivalent.
\begin{enumerate}
\item $\D$ is closed under binary unions.
\item For each $X$,
\[
                 k_\Sigma(X)=K\cup\bigcup_{x\in X}k_\Sigma(\{x\}).
\]
\item There is an equivalent basis consisting of nullary and unary rules.
\end{enumerate}
After removing the forced letters and identifying mutually implying ones, the models in this case are the up-sets of a partial order.
\end{proposition}
\begin{proof}
Under (1) the union in (2), including $K$, is closed and contains $X$. The opposite inclusion of the right side in the left always follows from monotonicity. Use the constants in $K$ and every implication $x\imp y$ for $y\in k_\Sigma(\{x\})$ to see (2) implies (3). The union of two models of nullary and unary rules is again a model. Off $K$ the relation $x\le y$ when $x$ implies $y$ is reflexive and transitive. Its quotient by mutual implication is a partial order. Pullback of an up-set together with $K$ and projection after deletion of $K$ are inverse operations by (2).
\end{proof}
An apparent change of logic can thus be tested for reduction to a change of order. The two-element obstruction to union closure gives a short refutation of any proposed reduction of this kind on the same letters.

\subsection{Rules about experiments and rules about the world}
There are two ways to read $p\imp q$ at this level. It can constrain every possible target up-set, or it can constrain the investigator to ask $q$ only after asking $p$. The latter places a condition on histories and need not entail any dependence of answers.

Take a chain of two tests $p<q$ as a precedence constraint on experiments and allow all four answer strings. The string $10$ is attainable. As a constraint on answers the same comparison excludes $10$. Conversely a monotone target admits a policy asking $q$ first. Thus neither interpretation implies the other. A type system for research records should distinguish an order on actions from an order on propositions even when displayed by the same diagram.

\reading{Two meanings of an arrow. The top row rules out one valuation. The lower row rules out a temporal order even if the answers respect the implication.}{
\node[box,text width=2.8cm,minimum height=0.8cm](a) at (0,2){$+p$};\node[box,text width=2.8cm,minimum height=0.8cm](b) at (4.2,2){$+q$};
\node[warn,text width=2.8cm,minimum height=0.8cm](c) at (8.4,2){excluded answer\\$(1,0)$};
\node[test,text width=2.8cm,minimum height=0.8cm](d) at (0,0){ask $p$};\node[test,text width=2.8cm,minimum height=0.8cm](e) at (4.2,0){ask $q$};
\node[warn,text width=2.8cm,minimum height=0.8cm](f) at (8.4,0){excluded order\\$(q,p)$};
\draw[go](a)--node[note,above]{entails}(b);\draw[go](d)--node[note,above]{precedes}(e);
\draw[back](b)--(c);\draw[back](e)--(f);
}

\subsection{A rule change and its exact cost in lost models}
Let $\D$ be a family of candidates and let $r$ be a proposed constraint. Its rejection set is $E_r=\{U\in\D:U\not\models r\}$. The number of candidates lost by adjoining a collection $S$ is
\[
                    \ell(S)=\left|\bigcup_{r\in S}E_r\right|.
\]
For $S\subseteq T$ and $r\notin T$ one has
\begin{equation}
 \ell(S\cup\{r\})-\ell(S)\ \ge\
              \ell(T\cup\{r\})-\ell(T).
\end{equation}
Indeed the marginal loss is the cardinality of $E_r$ outside the already covered union. This is the diminishing returns inequality for coverage.

It is important that the population is fixed before the comparison. Suppose instead that the score is the number of new old-language consequences under forward chaining. Let the base contain no nontrivial rules and fix $X=\{a\}$. The gain of $b\imp c$ is zero at the empty rule set and one at $\{a\imp b\}$. Thus the same diminishing returns argument fails for a score of deductive production. The elementary distinction prevents an unjustified transfer of an optimization theorem from elimination of candidates to synthesis of proofs.

\subsection{A conservativity test for a quotient of questions}
Let $\pi:P\to Q$ be an onto monotone map of posets. Pullback sends up-sets of $Q$ to up-sets of $P$. Given $U$ on $P$, when can a single predicate on $Q$ stand for it?
\begin{lemma}\label{l:quot}
Such a predicate exists exactly when
\[
         \pi(p)\le\pi(q),\quad p\in U\quad\Longrightarrow\quad q\in U.
\]
It is then uniquely $\pi(U)$.
\end{lemma}
\begin{proof}
Necessity follows by pulling back an up-set. The condition implies constancy on each fibre, and surjectivity then gives upward closure of $\pi(U)$. Constancy also gives the pullback identity. Uniqueness follows from surjectivity.
\end{proof}
Equality of answers on the individual fibres is insufficient when $Q$ has new comparisons. Map an antichain bijectively to a chain of two points and put the lower point alone in $U$. All fibres are singletons. Its image fails upward closure. For a compiler which merges experimental questions, the premise in the lemma is the exact extra check. The next section turns the selection of which questions to retain into an optimization problem.

\section{Autonomous discovery and the choice of a question}\label{s:invent}
\subsection{Seven acts in one investigation}
The three-element order of Section~\ref{s:geom} is simple enough that nearly any strategy succeeds in three queries. A slightly larger example exposes a difference between counting alternatives and inventing a useful experiment. Consider the order
\begin{equation}\label{e:fence}
                   a<b>c<d>e
\end{equation}
with just the indicated strict comparisons. The middle letter $c$ affects both peaks. Does this give $c$ an advantage as a first question? In fact every first question has the same worst-case cost. The reason is a single target on which the investigator must inspect all five points.

We shall return to this example through seven mathematical acts. Structural perception finds the order beneath the names. Conceptual invention isolates a residual order. Conjecture generation proposes a relation between its size and the cost of inquiry. Theory synthesis asks whether that relation survives independent composition. Proof construction supplies a certificate of optimality. Axiomatic innovation changes which answers are admissible. Recursive research revises the policy when the changed problem defeats an earlier rule. The point of distinguishing these acts is that each can fail while the next, conditional on its input, remains valid.

\subsection{The exact price of discovery}
Let $j(P)=|\mathcal I(P)|$, and let $d(P)$ be the smallest worst-case number of point membership queries which identify an arbitrary up-set of $P$. A deterministic policy is a binary tree with internal nodes labelled by questions and leaves by proposed answers. The validity test is that every target reaches a leaf labelled by itself. This is a finite instance of exact learning by queries \cite{ang}. The allowed oracle differs from one that supplies a counterexample to a proposed full theory.

\begin{theorem}[Minimax recursion]\label{t:minimax}
For the empty order $d(\blank)=0$. For every other finite order,
\begin{equation}\label{e:minimax}
 d(P)=1+\min_{p\in P}\max\big\{d(P\setminus\uparrow p),
                                  d(P\setminus\downarrow p)\big\}.
\end{equation}
The optimal continuation after a consistent transcript depends, up to renaming, only on the induced order on its unresolved points.
\end{theorem}
\begin{proof}
Remove questions with a forced answer by replacing the node by the relevant subtree. A nonempty order has at least the empty and full up-sets, and either answer to any first question $p$ occurs. By Theorem~\ref{t:res} the two branches are precisely the two smaller problems in the formula. Any strategy must pay at least their larger optimum plus one. Conversely graft optimal strategies for the two residual orders onto a first question realizing the minimum. Labels on resolved bits are restored at the leaves. Induction on the number of points proves the formula and the continuation assertion.
\end{proof}
In particular
\begin{equation}\label{e:info}
           \left\lceil\log_2 j(P)\right\rceil\le d(P)\le |P|.
\end{equation}
A binary tree of depth $h$ has at most $2^h$ leaves, and every point may be queried. In general the first bound misses structural constraints on which partitions a question can produce.

\begin{proposition}[Chains and independent questions]\label{p:chain2}
For a chain of $n$ points $d=\lceil\log_2(n+1)\rceil$. For an antichain of $n$ points $d=n$.
\end{proposition}
\begin{proof}
The up-sets of a chain are indexed by a threshold in $n+1$ possible positions. Querying a median comparison leaves at most $\lceil(n+1)/2\rceil$ positions. Repeating gives the lower bound with equality. For an antichain all $2^n$ assignments are legal, so the two bounds in~\eqref{e:info} coincide.
\end{proof}

\subsection{The certificate of an answer}
An investigator sometimes knows which theory is intended and has only to convince another party. Given $U\in\operatorname{Up}(P)$, a certificate is a set of tested points whose answers determine $U$ uniquely among the up-sets. Define its two boundary sets by
\begin{equation}
               L_U=\min U,\qquad H_U=\max(P\setminus U).
\end{equation}
\begin{theorem}[A forced certificate]\label{t:boundary}
There is a unique inclusion-minimal certificate for $U$, namely $L_U\cup H_U$. Every exact policy asks all these questions on target $U$. A set of questions fixed in advance and sufficient for all targets must contain all of $P$.
\end{theorem}
\begin{proof}
All positives are forced by $L_U$ and all negatives by $H_U$. Removing one minimal positive from $U$ gives another up-set differing at that point only. Adding one maximal negative has the same effect. A certificate missing either such point cannot distinguish the two possibilities. A terminating path of an exact policy is a certificate, so it must ask all of them. Finally each $p$ is a minimal positive for $\uparrow p$, giving the last assertion.
\end{proof}
Put $\beta(P)=\max_U(|L_U|+|H_U|)$. Then $\beta(P)\le d(P)$. For long chains the maximum is two and the adaptive cost is unbounded. The difference measures the cost of finding the right certificate in the first place.

\begin{corollary}[Two layers]\label{c:height}
If $P$ has no chain of three distinct elements, $d(P)=|P|$.
\end{corollary}
\begin{proof}
Let $U$ consist of all maximal elements. They are incomparable and all minimal in $U$. The remaining elements are also incomparable, since a comparison between nonmaximal elements would extend to a chain of three. Thus the full order is the forced certificate.
\end{proof}
For~\eqref{e:fence} the target $\{b,d\}$ requires five answers. The number of up-sets is thirteen. With neither peak selected there is one. With just $b$ selected there are two choices for $a$ and none of the other lower points is allowed, giving two. Similarly just $d$ gives two. With both selected one can choose any subset of the three lower points, giving eight. Hence the information bound is four and no policy attains it.

\reading{The five-point obstruction. Each of the five single flips of the indicated target is legal. A transcript omitting even one point admits another answer.}{
\foreach \x/\u in {0/a,3/c,6/e}{\node[point,draw=rust,fill=rust!6](\u) at (\x,0){$\u$};\node[note,text=rust] at (\x,-.68){absent};}
\foreach \x/\u in {1.5/b,4.5/d}{\node[point,draw=lake,fill=lake!10](\u) at (\x,2){$\u$};\node[note,text=lake] at (\x,2.68){present};}
\foreach \a/\b in {a/b,c/b,c/d,e/d}{\draw[go](\a)--(\b);}
}

\subsection{A lower bound from a sequence of possible first moves}
The preceding obstruction concerns one target. In other examples no single target requires as many questions as a worst-case policy. A useful proof of a lower bound must then quantify over possible first moves.
\begin{definition}
A certificate that $d(R)\ge h$ is trivial for $h=0$. For $h>0$ it consists of a nonempty $R$ and, for every $p\in R$, a choice of one of the two residual orders with a certificate for $h-1$. Identical subproblems may share a certificate.
\end{definition}
\begin{proposition}\label{p:dual}
Such a certificate exists exactly when $d(R)\ge h$. A tree identifying all targets with height at most $h$ and a certificate of this lower bound together prove optimality without relying on the search procedure which found them.
\end{proposition}
\begin{proof}
For $h>0$,~\eqref{e:minimax} is at least $h$ precisely when each permitted first move has a branch of value at least $h-1$. Induct on $h$ and note that the empty order admits no positive claim. The upper tree proves the opposite inequality by direct simulation.
\end{proof}
The dual certificate uses an existential choice of a bad answer for every choice of question. It need not preselect the same bad target across all policies. A common logical error in accounts of research strategy is to switch these quantifiers after seeing the output of one successful search.

Equalities are sometimes certified from their two sides by arguments of different kinds. A manuscript on the Birch--Swinnerton-Dyer rank conjecture, released in December, reports such a proof for every elliptic curve over the rationals \cite{bsd386}. Given $m$ independent rational points, two estimates for one weighted loss $W$, along the rows and down the columns of a subdivision of a long interval, yield $2m\le W\le m+Q$, where $Q$ collects coincidences of local conditions at prime powers; as the interval grows the order of vanishing of $L(E,s)$ at $1$ is therefore at least $m$. In the other direction the points are constructed from the vanishing: a quadratic coefficient of a dimension count equals the order of the zero, cross terms in two varied vanishing orders give inner products, and a realized Gram matrix of maximal rank produces the independent directions, from which rational points are recovered. The mean of the sign matrix $(\xi_i\xi_j)$ is the identity for every $n$ although every realization has rank one, so the existence claim rests on a second moment of an actual matrix. One side supplies an inequality on heights, the other a construction; as with the upper tree and the dual certificate above, neither replaces the other.

\subsection{Allowing conjunctions of tests}
In an enlarged experimental language one may ask whether $S\subseteq U$ for an arbitrary subset $S\subseteq P$. The positive answer fixes $\uparrow S$. The negative answer expresses a disjunction of failures. It need not leave the family of all up-sets of a smaller residual order.

\begin{example}
Let $P=\{p,q\}$ be an antichain. A negative response to the question whether both are present leaves
\[
                     \blank,\quad\{p\},\quad\{q\}.
\]
There is no forced bit. The original residual construction would leave both points and predict four candidates. The actual family is not closed under union.
\end{example}

\begin{theorem}[A limit on stronger questions]\label{t:group}
For an antichain of $n$ points even arbitrary binary questions cannot improve the worst-case $n$ bound. For a two-level complete order with $m\ge1$ lower and $m$ upper points, every lower point below every upper one, point queries require $2m$ questions, while allowing subset queries gives the exact optimum $m+1$.
\end{theorem}
\begin{proof}
The antichain follows by leaf counting. Write $L_0,H_0$ for the two levels in the second order. An up-set either contains all of $H_0$, in which case its lower part is arbitrary, or is a proper subset of $H_0$. There are $2^{m+1}-1$ possibilities, so at least $m+1$ binary questions are required. Test first whether $H_0\subseteq U$. If yes ask the $m$ lower bits. If no ask the $m$ upper bits and infer that every lower bit is absent. The point-query lower bound follows from Corollary~\ref{c:height}.
\end{proof}

\reading{An added question halves the leading cost on a complete two-level order. The upper and lower levels each contain $m$ points.}{
\node[box,text width=3.4cm,minimum height=1.0cm](a) at (4.2,3.1){$H_0\subseteq U$\,?};
\node[test,text width=3.4cm,minimum height=1.0cm](b) at (0.5,1.45){ask all lower bits\\$2^m$ candidates};
\node[warn,text width=3.4cm,minimum height=1.0cm](c) at (7.9,1.45){ask all upper bits\\$2^m-1$ candidates};
\node[note](d) at (0.5,0){$U=H_0\cup(U\cap L_0)$};
\node[note](e) at (7.9,0){$U\subsetneq H_0$};
\draw[go](a)--node[note,above left]{yes}(b);
\draw[go](a)--node[note,above right]{no}(c);
\draw[go](b)--(d);\draw[go](c)--(e);
}
Here a change in the experimental language has an exact measurable consequence. If the cost of asking about $H_0$ is $m$ separately billed observations, the advantage of this particular strategy disappears. The charge for constructing a question is inseparable from a claim about its efficiency.

\subsection{Expressibility of a new question in the old vocabulary}
For a maximal one-letter extension an old premise $X$ gives the test
\begin{equation}
           h\in d_U(X)\quad\Longleftrightarrow\quad
                       J(c(X))\subseteq U,\qquad
           J(F)=\{p\in P:F\subseteq p\}.
\end{equation}
This is formula (2.9) of Part I. Thus some group questions already occur as old-input experiments. The condition for realizing an arbitrary subset query is an equality of up-sets.
\begin{proposition}\label{p:grouptranslate}
The query $S\subseteq U$ agrees for every up-set $U$ with some old-input query exactly when $\uparrow S=J(F)$ for a closed $F$. Equivalently
\[
                         J\left(\bigcap_{p\in S}p\right)=\uparrow S.
\]
\end{proposition}
\begin{proof}
An up-set contains $S$ exactly when it contains $\uparrow S$. Two up-sets imposing the same containment test on all up-sets are equal by testing each against the other. The least old premise with the intersection as its closure need not be unique, but taking $F$ itself always works. Finally $\cap S=\cap(\uparrow S)$ and $\cap J(F)=F$ by separation. This proves the criterion in both directions.
\end{proof}
The comparison closes a loop in the proposed methodology. A policy suggests an economical question, a representation test determines whether the existing language can express it, and a failure yields a specific support one might add. Theorem 6.5 of Part I determines a minimum family of additions which handles every such request at once.

\section{A common principle of generation}\label{s:unity}
\subsection{The common object is a family of distinctions}
To treat algebraic structures, geometric spaces, arithmetic assertions, probabilistic models and computations together, one can abstract the distinction a test makes. The abstraction should return a theorem to each example and identify what it has thrown away. We use a finite set $\Omega$ of hypotheses and a family $\mathcal Q$ of functions on it. The values of a function may themselves be mathematical objects with an agreed criterion of equality.

For $S\subseteq\mathcal Q$ define
\begin{align}
 s\equiv_S t&\quad\Longleftrightarrow\quad
               q(s)=q(t)\text{ for every }q\in S,\\
 \Gamma(S)&=\{q\in\mathcal Q:\equiv_S\ \subseteq\ \ker q\}.
\end{align}
Here $\ker q$ denotes the equivalence relation of equality of answers. The operation $\Gamma$ generates all the experiments determined on this population by the recorded answers.
\begin{theorem}[Universal observation]\label{t:obs}
The map $\Gamma$ is a closure. An experiment $q$ belongs to $\Gamma(S)$ exactly when there exists a function $u$ on the image of
\[
               e_S:\Omega\to\prod_{r\in S}A_r,\qquad
                           s\mapsto(r(s))_{r\in S}
\]
with $q=u e_S$. This $u$ is unique. The quotient $\Omega/{\equiv_S}$ is universal for all functions constant on the classes.
\end{theorem}
\begin{proof}
Each member of $S$ is constant on the equivalence classes. Enlarging $S$ refines the classes, so increases $\Gamma(S)$. Since $\equiv_{\Gamma(S)}$ is exactly $\equiv_S$, idempotence follows. Set $u(e_S(s))=q(s)$. It is well-defined precisely under the displayed kernel containment, and its values are forced. The image is canonically identified with the quotient, giving the universal assertion.
\end{proof}
This is a generalization in domain, not in proof difficulty, of the descent test in Part I. The next two consequences explain why it is useful to keep the experiments instead of compressing the result to a single equivalence relation.

\subsection{A criterion for identifying any prescribed output}
Suppose the aim is to determine $f:\Omega\to D$ rather than every detail of a hypothesis. Define
\[
 \mathcal E_f=\{\{s,t\}:f(s)\ne f(t)\},\quad
 C_q=\{\{s,t\}\in\mathcal E_f:q(s)\ne q(t)\}.
\]
Then a nonadaptive choice $S$ suffices exactly when
\begin{equation}\label{e:cover}
                        \mathcal E_f=\bigcup_{q\in S}C_q .
\end{equation}
Indeed a missing pair contradicts factorization, and any failure of factorization supplies such a pair. A target is identifiable by any finite policy using $\mathcal Q$ only if all relevant pairs can be covered. Conversely if they can be covered then even a nonadaptive finite list suffices since $\mathcal E_f$ is finite.

\begin{proposition}[Essential tests]\label{p:essential}
Assume the target is identifiable. A test $q$ occurs in every sufficient nonadaptive set exactly when some relevant pair is distinguished by $q$ alone. On each of these two hypotheses every correct adaptive policy must eventually ask $q$.
\end{proposition}
\begin{proof}
If no such pair exists then $\mathcal Q\setminus\{q\}$ covers all pairs. If a pair exists, all other tests give identical answers on it. Following the common transcript until a distinction is made proves the adaptive assertion.
\end{proof}
This identifies precisely what the two nearly identical up-sets in Theorem~\ref{t:boundary} accomplish. They make a particular query compulsory. We now exhibit the same structure in three other classes of experiments.

\subsection{Algebra and geometry. Linear observation}
Let $k$ be a finite field, $W$ a finite-dimensional $k$-space and $\Omega=W$. The tests are linear forms in $W^\vee$. If $S$ is any family of them then
\begin{equation}\label{e:linear}
                \Gamma(S)=\operatorname{span}_k S.
\end{equation}
The inclusion from right to left is direct. Conversely, if $\ell$ is outside the span, choose a basis of the span and extend it first by $\ell$, then to a basis of $W^\vee$. The dual vector for $\ell$ vanishes on $S$ and has $\ell$-value one. It and zero form a separating pair.

\begin{corollary}\label{auto:II:2}
To recover an unknown vector of $k^n$ by linear forms requires $n$ queries in the worst case, adaptively or otherwise. To recover a linear image $T(w)$ when all forms are available requires exactly $\rk T$.
\end{corollary}
\begin{proof}
Query a basis of the row space of $T$. For a lower bound follow the path at zero. Every vector in the common kernel of its queries reaches the same leaf. Correctness requires that kernel to lie in $\ker T$, so the span of the chosen forms contains the row space by~\eqref{e:linear}. This takes at least $\rk T$ forms.
\end{proof}
Geometrically the remaining possibilities after a consistent transcript are an affine translate of the common kernel. Its dimension drops by one exactly at an independent query. Contrast this with a poset, where one positive answer may decide many comparable points while a negative answer decides only one. Both systems have a closure of determined experiments, but exchange is special to the linear one.

\subsection{Arithmetic. Products of residue observations}
Let $\Omega=\Z/N\Z$ and let $q_d$ be reduction modulo a positive divisor $d$ of $N$. For a collection $S$ of permitted divisors put $l=\operatorname{lcm}_{d\in S}d$, with empty least common multiple one. Two residues are indistinguishable precisely when their difference lies in $l\Z/N\Z$. Consequently
\begin{equation}\label{e:arith}
           q_e\in\Gamma(\{q_d:d\in S\})\quad\Longleftrightarrow\quad e\mid l
\end{equation}
for $e\mid N$. In the negative case $0,l$ are a separating pair. Since $e\nmid l$, these are distinct modulo $N$.
\begin{example}
For $N=60$ take the available tests $4,6,10,15$. The target is the full residue. A pair covering $60$ is $4,15$. The test $4$ is essential since the other least common multiple is $30$. No other single test is essential. In fact $4,6,10$ suffice without $15$. The distinction between essential and present in a smallest cover can be seen here without any asymptotics.
\end{example}

\begin{proposition}[No adaptive saving for coset tests]\label{p:cosets}
Let $G$ be a finite group, the tests be right-coset observations $g\mapsto H_i g$ for subgroups $H_i$, and the target $g\mapsto Kg$. For a finite test list with fixed positive costs, the minimum worst-case cost equals the least cost of a subfamily satisfying
\[
                         \bigcap_{i\in S}H_i\subseteq K,
\]
or infinity if none exists.
\end{proposition}
\begin{proof}
On the identity path any element of the intersection produces the same answers as the identity. It must belong to $K$, giving necessity. Conversely if $H_i g=H_i g'$ for every chosen $i$, then $g'g^{-1}$ lies in the intersection and hence in $K$. The chosen tests thus suffice on every path. Repeated tests can only increase cost.
\end{proof}
Normality is unnecessary. The proof uses equality of cosets and the action by right multiplication. Both the linear and residue calculations admit this symmetry, whereas the lattice of up-sets need not admit a transitive symmetry of its targets.

\subsection{Probability. Identifying a law and observing a sample}
On a finite set $X$ suppose the unknown law is one member of a finite list $\Omega$ of probability vectors. The exact test of an event $E$ returns $\mu(E)$. The preceding factorization theorem applies to these real numbers. If the family of unknown laws is instead the entire simplex, the same argument works with no change in the set-theoretic factorization proof. For exact event tests one obtains
\begin{equation}
 E\text{ determined by }\mathcal S
 \quad\Longleftrightarrow\quad
 \one_E\in\operatorname{span}_{\R}\big(\one_X,\one_A:A\in\mathcal S\big)
\end{equation}
on the entire nonempty finite simplex.
\begin{proof}
Membership gives the probability by a linear expression, since $\mu(X)=1$. Otherwise choose a vector $v$ annihilating the span by the dot product but not annihilating $\one_E$. The sum of its entries is zero. Perturb the uniform law to the two laws $u\pm\epsilon v$ with $\epsilon>0$ small enough for all coordinates to remain positive. Their test answers agree and their probabilities of $E$ differ.
\end{proof}
Replacing exact probabilities by one sampled bit per test changes the problem. On two points let the two hypotheses assign success probabilities $1/3$ and $2/3$. Every finite sequence of independent bits has positive probability under either hypothesis. No finite deterministic stopping path of positive probability can justify error-free identification, since the same path has positive probability under the other law. Yet a single exact probability query suffices. The oracle specification is an essential part of a unification.

\subsection{Computation. Tests of a finite function}
Let $X$ be a finite set and $\Omega$ all functions $X\to\{0,1\}$. Querying $x$ evaluates the function there. For the target parity of the truth table, two functions differing at just $x$ have different parity. Hence all $|X|$ queries are required on every path. For the target existence of a positive value the all-zero path still requires every query, yet a single positive value supplies a certificate. This is a computational instance of the difference between discovery and certification.

\begin{theorem}[Independent composition]\label{t:add}
Take two finite identification problems with nonempty candidate sets and identifiable targets. Form their cartesian product with independent targets and tests acting on only one coordinate at a time. The minimum worst-case number of tests is the sum of the individual minima.
\end{theorem}
\begin{proof}
Concatenating optimal strategies gives the upper bound. On a nonempty current candidate set $A$ write $d(A)$ for the minimum remaining number of questions needed to know its target. A single test has at least one nonempty answer class $A'$ with $d(A')\ge d(A)-1$. Otherwise a strategy starting with that test would beat $d(A)$. This remains true for a forced answer. Answer each test using such a class in the tested coordinate. The current compatible set remains a nonempty product. The sum of the remaining costs falls by at most one at each step and is zero at a correct terminal state. The resulting path is realized by a candidate from the final product.
\end{proof}
For a disjoint union of posets every up-set is a pair of independent up-sets, so $d(P\sqcup Q)=d(P)+d(Q)$. In particular $m$ disjoint chains of length $n$ points have cost $m\lceil\log_2(n+1)\rceil$. The elementary information bound is only $\lceil m\log_2(n+1)\rceil$. With $n=2$ the difference tends to infinity. Joint questions which mix coordinates may invalidate the lower bound because compatible sets need no longer be products.

\subsection{The exact extent of the principle}
The common assertion of these examples is factorization through the observed quotient, with the covering criterion for its existence and a product law under independent testing. Linear span, least common multiple and unary propagation are different computations of the same closure of experiments in their specified domains. An arithmetic congruence has not become a linear equation over a field. A proof of an additional law such as exchange, absence of adaptive savings or availability of exact observations must be supplied separately.

This gives one answer to the question how to recognize a unifying principle proposed by an AI. Ask for a common statement, the comparison maps, a consequence carried from the common statement to the instances, and an instance which refutes an overextension. Those four outputs make the proposal open to correction by researchers in the fields it concerns.

\section{Recursive evolution and the memory of an investigator}\label{s:recursive}
\subsection{What the next operation can see}
A proposed dynamics of mathematical research often begins with a recurrence
\begin{equation}\label{e:rec}
                   M_{n+1}=G(M_n,E_n,C_n).
\end{equation}
Here $M_n$ includes the theory, the questions already asked and the current policy. The evidence $E_n$ may be a proof, a refutation or a new construction. The constraint $C_n$ records what is to be preserved. Before choosing a particular $G$ we ask whether the summary called $M_n$ contains enough information to make a next state well-defined.

Fix a finite state set $S$, a finite alphabet $A$ of actions, a deterministic transition $\delta:S\times A\to S$ and an output $o:S\to D$. The action may encode a pair of evidence and constraint after finite quantization. Invalid actions may be modelled by a separate error state with a distinct output. We extend $\delta$ to finite words by
\[
       \delta(s,\epsilon)=s,\qquad
       \delta(s,wa)=\delta(\delta(s,w),a).
\]
The observable response of $s$ is the function $w\mapsto o(\delta(s,w))$. Give two states equal status precisely when all these functions agree.
\begin{definition}
Set $s\sim_0 t$ when $o(s)=o(t)$ and inductively define
\begin{equation}\label{e:refine}
 s\sim_{n+1} t\quad\Longleftrightarrow\quad
    s\sim_n t\ \text{ and }\ \delta(s,a)\sim_n\delta(t,a)
                       \quad\text{for all }a\in A.
\end{equation}
Write $\sim_\infty$ for the intersection of these relations.
\end{definition}

\begin{theorem}[The least sufficient state]\label{t:state}
The relation $\sim_n$ identifies states agreeing on all words of length at most $n$. If the initial output partition has $b$ classes and $|S|=m$, the sequence stabilizes by $m-b$ steps. The quotient $S/{\sim_\infty}$ supports the output and all transitions. Every surjective state summary supporting the same output and transitions maps uniquely onto this quotient by a function commuting with the structure maps.
\end{theorem}
\begin{proof}
Induct on $n$, splitting each nonempty word into its first action $a$ and its suffix $w$. Each strict refinement increases the number of classes by at least one. Equality at one step implies equality thereafter by the fixed recursion, proving the bound. At stability each action sends equivalent elements to equivalent elements. Thus it induces a map on the quotient and the output already descends at level zero.

Let $q:S\to T$ be onto with $\bar o q=o$ and $\bar\delta(qs,a)=q\delta(s,a)$. If $q(s)=q(t)$ then induction on words gives equal summaries after every word, hence identical outputs. Consequently $s\sim_\infty t$. Assigning $q(s)$ to $[s]$ is well-defined and is forced by surjectivity. The map respects outputs and transitions by its formula.
\end{proof}
This is the familiar minimization argument for deterministic transition systems. Its role here is to distinguish a valid compression of a mathematical archive from a compression that may discard precisely the evidence needed to assess a later rule change.

\begin{corollary}[Shortest objections]\label{c:word}
If two states are separated at refinement $n$ for the first time, a shortest distinguishing word has length $n$. In particular any inequivalent pair admits a witness of length at most $m-b$, and the bound is attained for every $m\ge2$ with $b=2$.
\end{corollary}
\begin{proof}
The first part follows from the description by words. For sharpness take states $0,\ldots,m-1$, one action decreasing a positive integer by one and fixing zero, and output one exactly at zero. The pair $m-2,m-1$ first separates at length $m-2$.
\end{proof}
It is possible to recover a word while refining. At the first stage where the two elements fall into different successor blocks, store one action witnessing that split and follow the recorded disagreement on its successors. Every recursive call lowers the stage, so the procedure terminates.

\reading{A sequence of tests of future behaviour. With output one only at state zero, the last two states have the same immediate output and first disagree after three actions.}{
\foreach \x/\n in {0/0,1.8/1,3.6/2,5.4/3,7.2/4}{\node[point](s\n) at (\x,1){$\n$};}
\foreach \n/\j in {1/0,2/1,3/2,4/3}{\draw[go](s\n)--node[note,above]{$a$}(s\j);}
\draw[go](s0) edge[loop above]node[note]{$a$}(s0);
\draw[lake,semithick](s0) circle(.5);
\draw[rust,decorate,decoration={brace,mirror,amplitude=4pt}](5.0,.3)--(7.6,.3)node[midway,below=6pt,font=\footnotesize]{test with $a^3$};
}

\subsection{A finite archive of theories}
Return to a finite alphabet $W$. Let $S$ consist of all closures on $W$. An action $+a$ adjoins the fact $\blank\imp a$, and let the output at a state $d$ be $d(\blank)$. If $w$ lists a set $X$ of asserted facts, repeated assertions allowed, the resulting output is $d(X)$. More precisely the revised closure is
\begin{equation}
                    d_X(Y)=d(X\cup Y).
\end{equation}
It is a closure by the three laws, since $X\subseteq d(X\cup Y)$. It is the least closure above $d$ making $X$ true. Indeed any such closure $e$ satisfies $X\cup Y\subseteq e(Y)$, so $d(X\cup Y)\subseteq e(Y)$.

\begin{theorem}[Memory for arbitrary fact interventions]\label{t:memory}
Under these actions and outputs the minimal state quotient of the full archive is the identity. If actions are restricted to letters of $V\subseteq W$ but outputs still report all letters, two states are equivalent precisely when their old-input tables $d|_{\Pow(V)}$ agree. If the output is further projected onto $V$, equivalence is equality of restrictions $\res_V d$.
\end{theorem}
\begin{proof}
Every word acts by adjoining the set of its letters, since $(d_X)_Y=d_{X\cup Y}$. Every permitted subset is realized by listing it once. Equality on words is therefore exactly the tabular equality claimed in each case. With $V=W$ the table is the closure itself.
\end{proof}
The finite census of Part I permits an actual memory bound. For four letters the 2,480 theories must all remain distinguishable if arbitrary fact interventions and the full output are retained. A fixed-length binary encoding uses at least twelve bits because $2^{11}<2480\le2^{12}$. If only three letters can be supplied and only those three are observed, there are exactly 61 equivalence classes, requiring six bits. Every old closure has a conservative extension by letting the remaining letter be independent. The stated bit counts address storage of a state identifier, excluding the cost of a transition dictionary.

\subsection{A limit on the revision of past decisions}
For abstract actions a distinguishing word can require $m-b$ steps, which is nearly the size of the whole state space. For fact interventions their commutativity and idempotence give the sharper universal bound $|W|$. It is possible to sharpen it once more.
\begin{proposition}\label{p:wordbound}
For distinct closures on a nonempty $n$-letter set with unrestricted fact interventions and full output, a shortest distinguishing word has length at most $n-1$. For every $n\ge1$ the bound is sharp.
\end{proposition}
\begin{proof}
The full input closes to itself for every closure. A difference must occur at a proper subset. Compare the identity with the theory whose sole rule is $W\setminus\{a\}\imp a$. The two tables differ exactly on the body of that rule, of size $n-1$.
\end{proof}
Conservation over a base does not remove this difficulty. If the missing letter is old and at least one premise is new, the displayed rule cannot fire at an old input. Both theories have the same old behaviour. For $n\ge2$ this realizes the bound even with that agreement, provided there is at least one new premise and one old conclusion.

\subsection{Recursive rules with positive feedback}
Suppose $\mathcal L$ is a finite lattice of candidate theories and $G_1,\ldots,G_k$ are monotone inflationary operations. A fair schedule is an infinite list of indices in which each index occurs infinitely often. It produces $s_{t+1}=G_{i_t}(s_t)$.
\begin{theorem}[Fair revision]\label{t:fair}
Every fair schedule from $s_0$ eventually reaches the same state, the least common fixed point above $s_0$. The number of strict changes is at most the length of a longest strictly increasing chain measured in edges. If every block of $B$ consecutive steps contains every index, convergence occurs within $B$ times that length.
\end{theorem}
\begin{proof}
The sequence is increasing and finite, hence eventually constant. Fairness then forces each operation to fix the final value. Any common fixed point above $s_0$ bounds all stages by monotonicity, giving minimality and uniqueness. Each nonstationary block starting at a state that is not a common fixed point must contain a strict change, since otherwise some applicable operation would leave the block unchanged in contradiction to its action. This proves the quantitative statement.
\end{proof}
The order-theoretic background is the fixed point theory of monotone maps \cite{tarski}. The proof above uses finiteness to obtain actual stabilization. Mere fairness gives no uniform bound on delays. One can repeat an identity operation for any prescribed finite time before permitting the first strict change.

\subsection{Relaxing one assumption at a time}
On the square $\Pow(\{a,b\})$, add $a$ only when $b$ is absent, and $b$ only when $a$ is absent. Both are inflationary. They are not monotone. From the empty state a schedule starting with the first reaches $\{a\}$ and one starting with the second reaches $\{b\}$. Both final states are fixed by both operations. They are incomparable.

If monotonicity is retained but inflationarity is dropped, consider the map interchanging $a$ and $b$ on subsets. It is a lattice automorphism. The singleton states form a period-two orbit. The bottom and top are fixed. The existence of fixed points says nothing about convergence from the chosen state.

Finally, if finiteness is dropped, take the monotone inflationary map on $\Pow(\N)$
\[
                 G(X)=X\cup\{0\}\cup\{x+1:x\in X\}.
\]
Starting from the empty set yields all finite initial segments. The union is the fixed point $\N$. To make even the union fail to be fixed, enlarge the alphabet by $\infty$ and add the rule $\N\imp\infty$, applied when all natural numbers are present in the input. The union of the finite stages misses $\infty$, which appears at the next step. A theorem of continuity is needed to stop at the first limit.

\subsection{Revision under adverse evidence}
The preceding theorem treats addition of consequences. Elimination of candidate theories is also monotone if it is ordered by reverse inclusion. Suppose each validated record $\alpha$ determines a constraint $H_\alpha\subseteq S$. Then
\[
                   K_{n+1}=K_n\cap H_{\alpha_n}
\]
preserves a target $s_\ast$ whenever $s_\ast$ satisfies every retained constraint. Every informative step removes a candidate, so $|K_0|-1$ informative steps suffice if one can continue distinguishing whenever more than one remains. This bound depends critically on the assumption that the target is stationary.

A changed definition can require withdrawing an earlier record. The correct state must then include more than the present intersection. Take $S=\{1,2\}$ and two distinct records $\alpha,\beta$ both asserting $\{1\}$. Histories containing only $\alpha$ and containing both have the same compatible set. Withdraw $\alpha$. One history permits both states, the other still permits only one. The intersection alone fails the test of Theorem~\ref{t:state} for this action.

\begin{proposition}[Sufficient memory for individual withdrawal]\label{p:withdraw}
Fix a finite list of record identifiers $J$ and an initial population $S$. For a given archive of active records let
\[
          E(s)=\{j\in J:j\text{ is active and excludes }s\}.
\]
When any subset of identifiers may be withdrawn, with withdrawal of an absent identifier treated as doing nothing, and the full compatible population is observed, two archives have the same future observations exactly when their functions $E$ agree.
\end{proposition}
\begin{proof}
After withdrawing $D$ a state $s$ is compatible exactly when $E(s)\subseteq D$. Equality of the functions suffices. Conversely one can recover $E(s)$ as the intersection of all withdrawal sets under which $s$ becomes compatible. This family is nonempty since $J$ is in it.
\end{proof}
The sufficient memory is an incidence relation between evidence and excluded candidates. A single integer recording the number of objections to a theory does not suffice for named withdrawals. The result specifies one of the data structures required in the architecture below.

\subsection{When a policy is part of the state}
Let the investigator have a finite set $\Pi$ of policies and a deterministic revision $\Psi$ as in Section~\ref{s:become}. The product of its old state with $\Pi$ is a state space to which Theorem~\ref{t:state} applies, provided actions, evidence and outputs are explicitly encoded. Projection back to the old state is valid precisely when two policy choices over one old state have the same future observable behaviour. If policies can choose different tests, the test identifier may itself be part of the output. In that case even one step can prevent projection.

An example gives a concrete recursive mechanism. Retain one of two possible test orders on the two-element chain. If the last target required two queries, switch orders. If it required one, retain the order. On a run of equal empty targets the order stabilizes after at most one switch. On targets alternating between the empty and full sets, start with the order which takes two questions on the first target. It will take two on every subsequent target and switch forever. Every individual identification is correct. The process of learning a policy nevertheless fails to converge. The point of this example is to keep the logic of correct inference separate from the dynamics of the mechanism choosing the inference.

\section{An architecture for mathematical inquiry}\label{s:umia}
\subsection{What has to be trusted}
The proposed Universal Mathematical Intelligence Architecture, abbreviated UMIA, is a division of responsibilities. Its central mathematical object is a dependency graph in which each accepted inference has a checkable local justification. A proposal may take any route to the graph. Admission of the proposal depends on the kind of claim it makes. The unrestricted architecture is a design. Section~\ref{s:pilot} implements a finite part and specifies exactly what was checked.

\reading{Proposed UMIA. Solid arrows carry evidence or requests. Dashed arrows carry revisions. Only the verification core licenses a mathematical assertion in the store.}{
\node[box,text width=4.4cm,minimum height=1.0cm](o) at (0,4.65){ontology graph\\versions and types};
\node[box,text width=4.4cm,minimum height=1.0cm](c) at (6.6,4.65){higher-categorical compiler\\maps and comparisons};
\node[box,text width=4.4cm,minimum height=1.0cm](g) at (0,3.1){generative geometry\\possible extensions};
\node[box,text width=4.4cm,minimum height=1.0cm](a) at (6.6,3.1){axiom synthesis\\proposed constraints};
\node[box,text width=4.4cm,minimum height=1.0cm](k) at (0,1.55){conjecture engine\\targets and tests};
\node[test,text width=4.4cm,minimum height=1.0cm](v) at (6.6,1.55){verification core\\proofs and refutations};
\node[warn,text width=4.4cm,minimum height=1.0cm](r) at (0,0){metamathematical agents\\revise the criterion};
\node[warn,text width=4.4cm,minimum height=1.0cm](e) at (6.6,0){theory evolution\\revisions and withdrawals};
\draw[go](o)--(c);\draw[go](o)--(g);\draw[go](c)--(a);\draw[go](g)--(k);
\draw[go](a)--(v);\draw[go](k)--node[note,above]{claims}(v);
\draw[go](v)--(e);\draw[back](e)--(r);\draw[back](r)--(k);
\draw[go](v.north)--(6.6,2.33)--(3.3,2.33)--(3.3,5.45)--(1.1,5.45)--(1.1,0 |- o.north);
\draw[back](e.east)--++(.5,0)|-(a.east);
}
\subsection{A typed record}
Use a logical name and an immutable version for each definition. Two definitions bearing the same printed name in different contexts may denote different objects. A record has the components
\begin{align}
 r&=(i,\sigma,\kappa,\varphi,D,w,v),\\
 D&=(i_1,\ldots,i_s).
\end{align}
Here $i$ is the identifier, $\sigma$ a signature and context, $\kappa$ the kind of claim, $\varphi$ the elaborated assertion, $D$ the ordered list of dependencies, $w$ the supplied evidence and $v$ the version of the checker and background environment. An identifier may refer to a theorem, a conjecture, an experiment or an interpretation. These are separate kinds. A proof cannot depend on an unproved conjecture except by adding it to the explicit assumptions of a conditional result.

The evidence attached to a counterexample consists of a model satisfying the named hypotheses together with the failed conclusion. A counterexample to a new implication in one finite presentation does not by itself refute an assertion in another presentation, even if the same symbols appear. The map relating the presentations is also data.

\begin{definition}
A record is locally admitted if all cited declarations are available in its context, their kinds authorize the proposed inference and the designated checker accepts its evidence against that context. A released package is a finite set of admitted records closed under dependencies together with a strict well-founded order in which dependencies precede uses.
\end{definition}
The requirement on order applies to logical dependence. A group of mutually recursive definitions admitted by a termination argument can be represented by one declaration with that argument attached. A mathematical cycle of conjecture, refutation and revision concerns successive versions of records, with new versions depending on old ones.

\subsection{The local-to-global argument}
Let $\mathcal B$ be an explicit list of background assumptions and base declarations. Suppose each local checker has the following soundness property, in a single specified metatheory:
\begin{equation}
 \left(\bigwedge_{j\in D_i}\operatorname{Valid}_{\mathcal B}(j)\right)
 \wedge\operatorname{Accept}_i(w_i)
          \quad\Longrightarrow\quad\operatorname{Valid}_{\mathcal B}(i).
\end{equation}
For a translation record validity includes the domain on which the translation was justified. For a mathematical proof it is validity of the translated statement subject to the declared assumptions.
\begin{theorem}[Composition of certificates]\label{t:audit}
Under these hypotheses every record in a released package is valid relative to $\mathcal B$. If $J$ is a set of withdrawn records, deletion of $J$ and all records depending transitively on $J$ leaves the largest dependency-closed subpackage disjoint from $J$.
\end{theorem}
\begin{proof}
Induct along the well-founded order. The local hypothesis and acceptance give the inductive step. A record retained after deletion has no dependency in the deleted set, since otherwise concatenating the dependency edge with a path to $J$ would delete it too. Conversely a closed subpackage retaining a record with such a path must also contain the endpoint in $J$, a contradiction.
\end{proof}
The second assertion concerns a selected proof graph. A deleted statement may have an alternative proof. A system preserving a single proof for each theorem can underestimate the number of results still supported by the available evidence.

\subsection{Alternative proofs and the danger of self-support}
Represent an alternative proof by a finite set of required records, so each conclusion has a family of possible premise sets. Let $B$ denote available source records, $D$ the finite set of declarations and $\mathcal A_i$ the alternatives for $i$. Define
\begin{equation}\label{e:evidenceoperator}
        H_B(X)=B\cup X\cup\{i\in D:\exists A\in\mathcal A_i,\ A\subseteq X\}.
\end{equation}
Use only alternatives whose local justification has been checked. A nullary alternative is permitted when a proof uses no records of the current graph.
\begin{proposition}[Supported declarations]\label{p:supported}
The least fixed point of $H_B$ above $B$ is precisely the set of declarations having a finite proof tree with available leaves or authorized nullary rules. Iterating from $B$ reaches it in at most $|D\setminus B|$ strict steps.
\end{proposition}
\begin{proof}
The stage of first appearance supplies a tree by choosing an available alternative at the preceding stage. In the other direction induction on height puts every finite tree conclusion in an iterate. The count follows from strict growth. Every fixed point containing $B$ contains every iterate.
\end{proof}
Take no sources and only the alternatives $\{p\}\imp q$ and $\{q\}\imp p$. The full set is a fixed point, and neither record has a finite justification. The least fixed point is empty. A rule accepting a claim merely because every cited claim also has an entry in the database would accept this cycle. This is a specific fault against which the verifier must be tested.

\subsection{Eight components and their exchange of evidence}
\key{Mathematical ontology graph}
The graph binds a name to its context and stores the dependencies required to reconstruct an assertion. It also stores the type of a failed experiment. A verified countermodel and a process stopped by lack of resources have different effects on the set of candidates.

\key{Higher-categorical compiler}
For an elementary translation it checks the satisfaction equation or an appropriate substitution law. For several translations it stores the comparisons between composite maps and checks their boundaries. Even for group-valued comparison data it must inspect a triangle equation. The simple quotient of states in Section~\ref{s:recursive} has no nontrivial higher cells and supplies no implementation of an unrestricted higher compiler.

\key{Generative geometry engine}
A finite implementation can enumerate admissible vertices of $K(P)$, produce its legal directions, and reduce to the residual complex after observations. A more ambitious implementation for a deformation problem would need its test rings, equivalence relation, obstruction classes and a means of transporting the data across a change of coordinates.

\key{Axiom synthesis engine}
The engine proposes additional rules and supplies a witness that their premises can occur when this matters. Before marking an extension conservative it searches for an old separating assertion or proves the required restriction equality. A successful check in the finite model addresses only the selected vocabulary.

\key{Conjecture engine}
An assertion is accompanied by a motivation and at least one reason to expect it might fail. For example a practical objection to the equality in the information bound~\eqref{e:info} is a large forced certificate. Searching for an up-set with a large boundary led to Corollary~\ref{c:height}. A negative outcome is retained as evidence for the revised question.

\key{Proof verification core}
The illustrative realization uses Lean 4 and a small finite checker. The foundations and syntax of Lean are documented in \cite{leanbook}. A proof term, its declaration and its imported definitions have to be checked together. If several systems are supported, a proof exported to another kernel also needs a translation argument. The same printed theorem name supplies no such argument.

\key{Theory evolution engine}
This component retains the order of revisions and makes the dependence of each proof on an earlier declaration explicit. It can use~\eqref{e:evidenceoperator} to recompute support after withdrawal. A change to a rule invalidates any stored local acceptance depending on its former meaning unless transport has been justified.

\key{Metamathematical research agents}
These may propose a new testing language or a change of the criterion of adequacy. In the finite example a useful proposal is to add a group question to a family of point questions. The proof of its benefit includes the cost assigned to that new question. A replacement of the checker itself requires its own correctness justification under a declared external standard.

\subsection{A transaction with a rejected axiom}
Take the old theory on independent $a,b$. Let $h$ be a proposed name for their conjunction, with rules~\eqref{e:def}. An experiment on old inputs returns $h$ only at $\{a,b\}$. Suppose the generator now proposes $a\imp h$, because all positive examples observed so far included $a$.
\begin{enumerate}
\item The ontology record identifies $h$ with its current rules. This makes $h\imp b$ available.
\item The proposed addition gives the derivation $a\imp h\imp b$. The old table at $\{a\}$ lacks $b$.
\item The extension is rejected as conservative by the explicit witness $(\{a\},b)$. Its new consequence is valid in the modified system, so the failed claim is conservativity.
\item The investigator withdraws $a\imp h$ and proposes $a,b\imp h$. Both elimination rules remain in force. The revised proposal is conservative, but the original definition already contains the proposed rule.
\end{enumerate}
Failure of the first proposal and redundancy of the second are both informative. Conflating them as unsuccessful proof attempts would conceal the difference between a false structural claim and a correct but unproductive one.

\subsection{A proposed question that changes the evidence}
Consider four surviving theories $a,b,c,d$. A new mathematical operation can be applied precisely to $a,b$. The investigator proposes to retain only the assertion that the current population lies in $\{a,b\}$. There are two ways to certify it. Ask about applicability directly, or test separately for $c$ and $d$ and obtain two negative answers. On a single theory these procedures compute the same bit. On an archive of possible theories the distinction can matter.

Suppose the records store only the range of answers to each test and the current population is $\{c,d\}$. The direct test records universal inapplicability. Each separate test records both values, exactly the record obtained from the full population. The conjunction still certifies applicability when both tests are uniformly negative. Its use on the opposite population has changed. The missing datum is which answers came from the same candidate.

For the architecture this gives an explicit test of a proposed compression. Apply the revision to both populations, compute both sets of protected answers, and exhibit the first difference. If these two populations must remain distinguishable, retain their joint readings or introduce a new test. Part III asks whether all successful repairs necessarily share a least language. To answer it we shall have to change the objects of inquiry from individual candidates to sets of possible candidates.

\subsection{What the investigator owes a critic}
The same archive suggests a test of the architecture itself. Give two investigators the same four candidates and withhold the population on which their proposed descriptions will be compared. Ask each to specify which records may be discarded. A proposed deletion must preserve the answer to every protected question on every population compatible with the retained record. In the example a critic can defeat the deletion by producing just two populations and one question. The critic need never recover the theory which generated the actual record.

There is a second, independent test. Let the investigator propose a new question after studying the archive. Freeze its interpretation on the original four candidates before supplying a fifth. A rule defined by a list of names may have no prediction for the fifth case. A rule defined by a mathematical property may make a prediction and fail. In the first case the missing evidence is an extension of the interpretation. In the second it is a justification for retaining the property after the failure. An architecture which records both outcomes as a negative answer loses the information needed to decide what to revise.

\subsection{Engineering limits}
A content digest can detect accidental changes to the bytes of a declaration. It says nothing about whether the declaration is the right formalization. A process exit code can establish that a particular run finished normally, and a kernel can check the term presented to it. Neither a digest nor a kernel decides whether a generalization captures the intended range of examples. The transaction above illustrates the missing judgement on a scale where a reader can make it directly.

To change scale one should first identify an invariant of the evidence pipeline that survives composition. Theorem~\ref{t:audit} and Proposition~\ref{p:supported} are such invariants conditional on local soundness. They allow different proposal mechanisms to be compared with the same acceptance rule. They do not allow the proposal mechanism to certify its own change of the acceptance rule without further argument.

\section{Five research centres and a common experiment}\label{s:centres}
\subsection{Division by mathematical responsibility}
A plausible programme for long-term research has five centres of work. These are proposed responsibilities, without any assumption about existing institutions. One can ask for something more demanding than a list of subjects. If the centres worked on a common mathematical object, which results would each receive, and which assertion would another centre be able to contradict?

Use as a common example a finite set $X$ and an unknown equivalence relation $E$ on $X$. A test at a pair returns whether $xEy$. The intended concept is a classification of the elements. Unlike the up-set example, equivalence introduces constraints linking triples of observations. We will see which parts of our theory survive this change.

\subsection{Centre for metamathematical foundations}
Its first obligation is to relate two accounts of the object. The relation account specifies reflexivity, symmetry and transitivity. The partition account specifies a family of disjoint nonempty subsets with union $X$. A partition defines an equivalence by co-membership, and an equivalence defines the partition of its classes.
\begin{lemma}\label{l:partition}
The constructions are inverse on the labelled set $X$. A function $f:X\to Y$ takes equivalent pairs to equivalent pairs exactly when it factors at the level of quotients, in the sense of a unique map $\bar f$ satisfying
\[
                        \bar f\pi_X=\pi_Y f.
\]
\end{lemma}
\begin{proof}
Co-membership has as its equivalence classes the original blocks. Equivalent elements have the same class, and equal classes imply equivalent elements by reflexivity. For the assertion about maps define $\bar f([x])=[f(x)]$. Its well-definedness is precisely preservation, and uniqueness follows from surjectivity.
\end{proof}
This centre supplies the translation needed to compare a proof about equivalences with a computation about partitions. The labelled set matters. Forgetting labels establishes only equality of block sizes up to permutation and can erase the answer to an individual test.

\subsection{Centre for generative geometry}
The partial observations consist of positive edges $Y$ and negative edges $N$ on $X$. Contract each connected component of the graph of positive edges to a vertex, retaining an edge between two contracted vertices when some negative edge joined their members. Call this graph $G_t$. A loop records a negative pair inside a forced positive component.
\begin{theorem}[Residual graph]\label{t:graph}
The observations are consistent precisely when $G_t$ has no loop. Compatible partitions are in bijection with the partitions of its vertices into independent blocks. The finest compatible partition is the positive component partition. There is a unique coarsest compatible partition if and only if the relation of equality or nonadjacency on the vertices is transitive.
\end{theorem}
\begin{proof}
Every compatible equivalence identifies all members of a positive component. A loop is therefore impossible. Without loops the component partition works. Merging components is permitted exactly when no negative edge is internal to a resulting block, proving the bijection. A coarsest partition must put every pair of nonadjacent vertices together since that individual merger is allowed. It cannot identify adjacent ones. Such a partition exists exactly when the indicated reflexive symmetric relation is transitive.
\end{proof}
The difference from Theorem~\ref{t:res} is precise. A consistent up-set problem always has an upper and a lower completion. A graph with one edge and a third isolated vertex has two incomparable maximal mergers, with no coarsest common solution. An architecture requiring every uncertainty state to be a lattice would discard this example.

\reading{From observed pairs to a residual graph. Positive evidence contracts the pair $1,2$. The forbidden merger is shown dashed. The isolated vertex can join either of the other two blocks.}{
\node[point](a) at (0,1.8){$1$};\node[point](b) at (1.8,1.8){$2$};
\node[point](c) at (1.8,0){$3$};\node[point](d) at (0,0){$4$};
\draw[very thick,lake](a)--node[note,above]{$+$}(b);
\draw[very thick,rust,dashed](b)--node[note,right]{$-$}(c);
\draw[go](2.85,.9)--node[note,above]{contract}(4.65,.9);
\node[test](m) at (5.8,1.8){$12$};\node[point](n) at (7.8,1.8){$3$};
\node[point](o) at (6.8,0){$4$};
\draw[very thick,rust,dashed](m)--(n);
}

\subsection{Centre for universal mathematical structures}
The residual graph admits a local decomposition law. Take two nonadjacent distinct vertices $u,v$. Write $G/uv$ for their contraction with incident edges combined and $G+uv$ for the graph with this edge added. Let $b_k(G)$ count partitions into exactly $k$ nonempty independent blocks.
\begin{proposition}[Contraction and separation]\label{p:graphrec}
For a loopless finite graph and a nonedge $uv$,
\begin{equation}
                   b_k(G)=b_k(G/uv)+b_k(G+uv).
\end{equation}
If $G$ is complete on $m$ vertices then $b_k(G)=[k=m]$. For $q$ named colours, the number of proper colourings is
\[
          \sum_{k=0}^{|G|}b_k(G)\,q(q-1)\cdots(q-k+1).
\]
\end{proposition}
\begin{proof}
A partition puts $u,v$ in the same block or in different blocks. These are the two displayed smaller problems. For the second count each partition into $k$ nonempty classes admits an injective assignment of labels to its classes. The empty product is one. For $k>q$ the falling factorial vanishes.
\end{proof}
The abstract fact shared with the up-set recurrence is the disjoint partition of possibilities by answers. The descriptions of the residual objects are different. An up-set problem deletes a principal part of an order. This problem contracts vertices or adds edges. Both permit a recursive proof of completeness of an experiment list.

\subsection{Centre for autonomous discovery}
A natural proposal is that transitivity always saves questions compared with inspecting all pairs. It is refuted by the partition into singletons. Every missing question leaves a merger of exactly that pair possible. A more informative result concerns the optimum certificate for each particular answer.
\begin{theorem}[Individual certificate for a partition]\label{t:partition}
Let $|X|=n$ and let the target partition have $k$ blocks. The minimum number of pair observations determining it is
\begin{equation}\label{e:partition}
                           n-k+\binom{k}{2}.
\end{equation}
The worst-case adaptive cost of identifying any partition by pair tests is $\binom n2$.
\end{theorem}
\begin{proof}
Within each block the positive edges must connect the block. Otherwise splitting it into positive components respects all observations. A connected graph on $m$ vertices requires at least $m-1$ edges, by counting the decrease in the number of components on adding edges. Summing gives $n-k$. Between any two blocks one negative observation is necessary, since in its absence those blocks could be merged. This gives the second term. Choose spanning trees and one edge between each pair of blocks to attain the bound. For the last statement use the singleton partition for the lower bound and inspect all pairs for the upper bound.
\end{proof}
The two terms pay for generation and separation. One can have an economical description of all the equivalences within blocks and still lack evidence that the blocks are distinct. This is a useful test of automatic concept discovery by clustering. A system which supplies only positive similarities has left the second term unaccounted for.

\subsection{Centre for mathematical self-evolution}
Finally allow withdrawal of pair observations as well as addition. A minimum certificate may be inadequate as a state for later revision. For a block of three elements compare a path of two positive edges with the full triangle. They determine the same block. Delete an edge common to both from the record. The path disconnects while the triangle stays connected.
\begin{proposition}[Exact one-failure redundancy]\label{p:red}
For a partition with blocks of sizes $m_1,\ldots,m_k$, using each unordered pair at most once, a record determining the partition and still determining it after erasure of any one recorded answer exists exactly when no $m_i=2$ and $m_im_j\ge2$ for all $i<j$. Its minimum size is
\begin{equation}
                     \sum_{i:m_i\ge3}m_i+2\binom k2.
\end{equation}
\end{proposition}
\begin{proof}
Every nontrivial block must stay connected after deletion of any edge. A two-point block cannot. On at least three vertices each vertex must have degree at least two, whence the graph has at least as many edges as vertices. A cycle attains the bound. Between any two distinct blocks one needs two distinct negative observations to prevent an undetected merger after losing one. There are $m_i m_j$ candidate pairs. When the conditions hold, the cycles and two chosen pairs for every block pair suffice by Theorem~\ref{t:partition}.
\end{proof}
For the singleton partition of a set of size at least two the requirement is impossible without a second source for the same observation. This is an exact boundary for a durability claim. A research centre studying revision needs to know whether two pieces of evidence are genuinely independent measurements or merely copies of a single declaration.

\subsection{What the exchange achieves}
A foundational translation produced the partition model. Geometry supplied the residual graph. The structural question yielded a recursion, the discovery question yielded a sharp certificate and the revision question changed its optimum. The last operation produces a new problem for the first centre. Duplicates of one observation must be represented by distinct evidence tokens if their erasures are meant to be independent. Thus an engineering requirement has changed the ontology of the example in an explicitly traceable way.

\section{How to evaluate a change of mathematical practice}\label{s:eval}
\subsection{Six claims that need different evidence}
A change in mathematical practice is not a numerical comparison between individuals. The historical reference to Grothendieck concerns the capacity of a conceptual language to alter the questions that become natural. Its importance can be judged only through the subsequent work it supports. To evaluate a proposed successor one can still specify which kinds of evidence would bear on particular claims.

\begin{table}[htbp]
\centering\small
\caption{Six levels of a proposed evaluation. The third column names a test which can weaken a claim at that level.}\label{tab:levels}
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
Level&Claim and evidence&Possible challenge\\
\midrule
L1&An object has a definition, an example and a nontrivial property.&Identify an old object under the stated equivalence.\\
L2&A language organizes several results with measurable economy.&Translate the examples back and include the cost of the definitions.\\
L3&A comparison carries a theorem to a second setting.&Test reflection and a boundary case outside the translation.\\
L4&A principle is characterized by a universal property.&Vary the class of admissible morphisms and check uniqueness.\\
L5&A theory predicts the effects of changing theories.&Exhibit a transition indistinguishable to its proposed invariant.\\
L6&A continuing investigator proposes, tests and revises problems.&Repeat on new subjects with independently selected goals and checks.\\
\bottomrule
\end{tabularx}
\end{table}
The levels in Table~\ref{tab:levels} are declarations of ambition. They are not a sequence of logical implications. A clever classification of possible extensions can be meaningful at L5 even if the particular examples selected by a given algorithm are uninteresting at L1. A system that proposes excellent conjectures can operate within a narrow, human-designed language. No finite experiment reported here establishes L6.

\subsection{The charge for asking a question}
So far a point has cost one. Suppose instead a test at $p$ needs an old generating set $X$ with $c(X)=p$. With positive weights on letters and a fixed read cost $\gamma>0$ put
\[
            w(p)=\gamma+\min_{c(X)=p}\sum_{x\in X}w_x.
\]
The minimum exists because $p$ is an available input. Section 6 of Part I gives a covering formulation of the inner optimization. The assumption here is that preparing an experiment is charged separately every time, with no reuse across questions.
\begin{theorem}[Weighted inquiry]\label{t:weight}
For positive finite costs, the optimal worst-case cost is $D_w(\blank)=0$ and
\begin{equation}
 D_w(R)=\min_{p\in R}
  \left(w(p)+\max\big\{D_w(R\setminus\uparrow p),
                        D_w(R\setminus\downarrow p)\big\}\right)
\end{equation}
for nonempty $R$. It obeys
\begin{align}
 D_w(P)&\ge\max_{U}\sum_{p\in L_U\cup H_U}w(p),\\
 D_w(P)&\le\sum_{p\in P}w(p).
\end{align}
For height at most two both bounds coincide.
\end{theorem}
\begin{proof}
In the proof of Theorem~\ref{t:minimax} replace the unit price at the root by $w(p)$, which is paid in either branch. The forced-certificate theorem yields the lower bound and querying all points yields the upper. The target consisting of the maximal points proves equality at height at most two.
\end{proof}

For a three-point chain of weights $1,M,1$ with $M\ge1$, querying the middle first costs $M+1$ in the worst case. Querying the least first can require $M+2$, since on a negative answer the two-point chain remains. However a different distribution of costs on a longer chain can make a noncentral test optimal. The following instance is useful when assessing claims based on balanced binary search.

\begin{example}[An expensive endpoint]
On a chain of seven points let the least point cost $M\ge4$ and every other point cost one. Querying the second point first costs $\max(1+M,1+3)=M+1$. The positive branch leaves only the least point and the negative branch a chain of five points. The target with just the least point negative has a forced certificate including the two least points, giving the matching lower bound. Starting with the fourth point incurs at least $M+2$ by the same target. Thus a policy minimizing the maximum number of answers can charge more than a policy permitting an additional answer.
\end{example}
\reading{On seven ordered points a costly endpoint changes the optimal split. The indicated leaf costs include the first test.}{
\foreach \x in {1,...,7}{\node[point](s\x) at (1.25*\x,2.2){$\x$};}
\foreach \i/\j in {1/2,2/3,3/4,4/5,5/6,6/7}{\draw[go](s\i)--(s\j);}
\node[note,text=rust] at (1.25,2.95){$M$};
\foreach \x in {2,...,7}{\node[note] at (1.25*\x,2.95){$1$};}
\node[test,text width=1.8cm,minimum height=0.9cm](y) at (1.35,0){yes\\$1+M$};\node[box,text width=1.8cm,minimum height=0.9cm](n) at (5.95,0){no\\$1+3$};
\draw[go](s2)--(y);\draw[go](s2)--(n);
\draw[lake,thick](s2) circle(.46);
}

\subsection{When a price can be shared}
If a test requires a set $A_p$ of preparatory facts and each fact is paid for once, the state must record the prepared set $Z$. Let $w(A)=\sum_{x\in A}w_x$. The correct recursion uses
\begin{align}
 D(R,Z)=\min_{p\in R}\big\{&\gamma+w(A_p\setminus Z)\\
 &+\max_{\epsilon\in\{+,-\}}D(R_{p,\epsilon},Z\cup A_p)\big\},\nonumber
\end{align}
where $R_{p,+}$ and $R_{p,-}$ delete the up-set and the down-set respectively. We assume that preparing additional facts has no independent influence on the target or permitted tests. At a terminal state the cost is zero. Conditioning on the first action proves the formula provided one can exclude tests with forced answers. Here a forced test can prepare facts, but deleting it and paying for those facts on their first later use never increases the total on a path. Hence it may indeed be omitted.

If a test can be prepared in several ways, include a minimization over implementations at that node. Selecting a cheapest implementation in isolation can be wrong. Consider two compulsory independent questions. The first can use either $\{x\}$ of cost two or $\{y\}$ of cost three. The second requires $\{y\}$. Paying three initially can avoid paying two at any stage. The correct total preparatory cost is three, and selecting the cheaper preparation of the first question in advance can raise it to five.

\subsection{Expected cost and the choice of a prior}
Fix a finite identifying collection of tests of positive cost. Let $\mu$ be a probability distribution giving positive mass to every candidate. At a node with compatible set $K$ write $\mu_K$ for the conditional law. For each informative test $q$ let $K_a=\{s\in K:q(s)=a\}$. The minimum expected cost under exact identification satisfies
\begin{equation}\label{e:expect}
 E(K)=\min_q\left(w(q)+
                  \sum_{a:K_a\ne\blank}\frac{\mu(K_a)}{\mu(K)}E(K_a)\right)
\end{equation}
with terminal cost zero. The law of total expectation and independent choice of a subtree after each answer give the recurrence. A residual order stripped of labels need not encode the posterior. Two isomorphic residual orders can have different point masses and require different first questions.

For a two-point chain $p<q$ with probabilities $a,b,c$ on $\blank,\{q\},\{p,q\}$ respectively, both first moves have worst cost two. Asking $p$ first costs $2-c$ on average. Asking $q$ first costs $2-a$. The sign of $a-c$ decides. The recurring temptation to identify a good mathematical taste with a single optimal decision rule is already problematic on this example. A judgement about the expected value of a question depends on the distribution of future situations in which its answer will be used.

A conclusion can be independent of the prior for a second reason: an estimate may hold uniformly over the nuisance choices. In the rank argument cited above \cite{bsd386}, the lower bound for the correction $Q$ is uniform over all auxiliary choices used to form it as the range of prime powers grows. Averaging over these choices is therefore legitimate, and the averaged $Q$ converges to a weighted count of prime powers whose limit is the order of vanishing. Independence of the prior is here a consequence of worst-case control rather than of any symmetry, and the same limit is reached for every law on the auxiliary choices.

\subsection{An information bound with its equality conditions}
For unit binary tests the expected depth of any exact tree on a finite population with probabilities $\mu_s>0$ is at least
\[
                 \mathcal H(\mu)=-\sum_s\mu_s\log_2\mu_s.
\]
Indeed let $\ell_s$ be the leaf depth of each hypothesis in a deterministic tree. After irrelevant branches are pruned, different hypotheses reach different leaves, so $Z=\sum_s2^{-\ell_s}\le1$ by assigning halves of a unit mass to child nodes. Put $\nu_s=2^{-\ell_s}/Z$. Then
\[
 \sum_s\mu_s\ell_s-\mathcal H(\mu)=
      \sum_s\mu_s\log_2(\mu_s/\nu_s)-\log_2 Z\ge0.
\]
The first sum is nonnegative by the concavity of the logarithm applied to $\nu_s/\mu_s$. Equality requires $Z=1$ and $\mu_s=2^{-\ell_s}$ for all $s$. These are necessary conditions on the tree. The available experiments may prevent such a tree from being realized.

For the full up-set problem the prior chosen on isomorphism classes matters, as the orbit calculation in Section~\ref{s:geom} shows. Reports should include the population and aggregation rule as mathematical data. For a question about originality, a baseline that includes isomorphic reformulations on both sides of a split can reward memorization of a renamed object.

\subsection{A criterion for assessing autonomy}
Within a bounded model, report the target class, the permitted interventions, which expenses are charged, the terminal certificate and the rule by which the next investigation is selected. Keep these five coordinates available for comparison. If two policies have cost vectors $(2,10)$ and $(5,4)$ for discovery and communication, neither dominates. Under weights $(1,\lambda)$ their costs agree at $\lambda=1/2$. A change of audience can reverse the ordering.

The deeper limitation is that a decision problem starts with a target class. At L6 the investigator is partly responsible for proposing the class itself. Evaluating this choice requires another mathematical community to articulate what was gained, including consequences the proposer did not anticipate. No numerical optimization in this part supplies a substitute for that independent judgement. The next section therefore asks which changes of target can themselves be made mathematically inspectable.

\section{Three directions for the mathematics of mathematics}\label{s:directions}
\subsection{A space of theories with directed paths}
A space of theories ought to record both equivalences and irreversible changes. Passing immediately to a set of components discards automorphisms. Making every transition invertible can also erase a distinction which a researcher wants to retain. We begin with a finite construction where the difference can be calculated.

Fix a finite base theory $c$ and a finite reserve $H$ of names. Let $\mathcal T$ have as objects pairs $(J,d)$ with $J\subseteq H$ and $d$ an extremal extension over $V\sqcup J$. Put one arrow $(J,d)\to(K,e)$ if $J\subseteq K$ and $e$ restricts to $d$. The arrows compose by restriction. Put $B=\operatorname{Up}(P)$ and let $B_\bot$ be the poset with a new least element $\bot$ below the \emph{discrete} set $B$. Here $\bot$ means an unused name, and is distinct from a used name with empty support.
\begin{theorem}[A finite theory space]\label{t:space}
The directed space $\mathcal T$ is isomorphic as a poset to
\begin{equation}
                              (B_\bot)^H .
\end{equation}
Two objects have a common extension in this category precisely when their labels agree on their common domain. In that case their union is the least common extension. The representation is characterized by a natural bijection from maps of a test poset $Q$ into $\mathcal T$ to $H$-indexed families of monotone maps $Q\to B_\bot$.
\end{theorem}
\begin{proof}
Each used name gives one up-set of the fixed irreducible order by the maximal classification in Section~\ref{s:become}, with the same proof for several letters by taking the label in each coordinate. Unused names give $\bot$. Restriction deletes coordinates, so an arrow is precisely a coordinatewise increase in the specified flat order. This yields the isomorphism. Two distinct used values have no simultaneous upper bound. Equal used values and unused positions combine by union of partial assignments. For the last assertion take the coordinate maps and conversely assemble them pointwise. Precomposing by a monotone map commutes with these operations.
\end{proof}
The poset has an initial object. The nerve of a category has $k$-simplices given by composable strings of $k$ arrows. Here the initial object can be prepended to every chain, so the order complex is a cone and its realization is contractible. This is a universal property for a particular set of labels and transitions. It does not produce a universal moduli space of all mathematical theories.

\subsection{The topology of a prohibition}
Now forbid the investigator to stay at the empty language. Put $\mathcal T^\circ=\mathcal T\setminus\{\bot^H\}$ and assume $h=|H|\ge1$, $j=|B|$. The change appears minor, yet it alters the topology.
\begin{theorem}[Nonempty partial assignments]\label{t:join}
The order complex of $\mathcal T^\circ$ is the barycentric subdivision of the join of $h$ discrete sets, each of size $j$. Its reduced Euler characteristic is
\begin{equation}
                         (-1)^{h-1}(j-1)^h .
\end{equation}
Over a field its reduced homology vanishes outside degree $h-1$, where its dimension is $(j-1)^h$.
\end{theorem}
\begin{proof}
Take vertices $(x,U)$ with $x\in H$ and $U\in B$. A face selects at most one vertex of each name, exactly the definition of the join of the discrete sets. Its nonempty faces are the nonempty partial assignments and inclusions give their transitions. A simplex of the subdivision is a chain of these faces. There are $\binom{h}{k}j^k$ faces with $k$ vertices, giving the Euler characteristic by the binomial theorem including the empty face in reduced degree $-1$.

For a direct chain calculation order the names. In factor $x$ use the two-term complex $k^j\to k$ with summation in degrees one and zero, now writing $k$ for the coefficient field. A tensor of basis vectors selects a vertex in each factor of degree one and no vertex in the remaining factors. The tensor differential deletes one selected vertex at a time, with the sign determined by the number of earlier selected vertices. Thus degree $r$ corresponds to augmented simplicial chains in degree $r-1$. Each factor splits as its summation kernel in degree one and a contractible pair by selecting any one vertex. In the expanded tensor product every summand containing a contractible pair is contractible, using its contracting homotopy on that factor with the tensor sign. The remaining summand is the tensor product of the kernels in degree $h$, of dimension $(j-1)^h$. The subdivision has the same realization, obtained by placing the barycentric vertices at the face centres and triangulating each face along the chains. This gives the assertion.
\end{proof}
For two names and two labels the nonempty assignment complex is the subdivision of a four-cycle. With the empty object present it becomes a cone. The class in degree one detects the exclusion of a neutral starting state. It does not detect a failure of consistency of any individual assignment.

\reading{Two names with two possible labels each. The square on the left is the join of the two discrete choices. Its subdivided boundary on the right records nonempty partial assignments. Coning it from the empty assignment fills the cycle.}{
\foreach \dx in {0,6}{
\foreach \i/\x/\y/\l in {1/0/1.55/{x_0},2/1.55/0/{y_0},3/0/-1.55/{x_1},4/-1.55/0/{y_1}}{
\node[point] (v\dx-\i) at (\x+\dx,\y){$\l$};}
\foreach \i/\j in {1/2,2/3,3/4,4/1}{\draw[ink](v\dx-\i)--(v\dx-\j);}}
\foreach \x/\y in {.775/.775,-.775/.775,-.775/-.775,.775/-.775}{\fill[lake](6+\x,\y)circle(3pt);}
\node[warn](z) at (6,0){$\blank$};
\foreach \x/\y in {0/1.23,0/-1.23,1.23/0,-1.23/0,.775/.775,-.775/.775,-.775/-.775,.775/-.775}{\draw[rust,densely dashed](z)--(6+\x,\y);}
}

\subsection{A generating invariant with a stated transformation law}
The count $j(P)$ determines the preceding homology dimensions but cannot determine the cost of questioning. Both the three-point chain and the two-point antichain have four ideals. To see a distinction in query cost take instead a chain of twelve points and the five-point order~\eqref{e:fence}. Both have thirteen ideals. The former has adaptive cost four, the latter five. Thus even the collection of homology groups just computed for every number of names misses a distinction of the research task.

Consider the polynomial
\begin{equation}
                  B_P(t)=\sum_{U\in\operatorname{Up}(P)}
                           t^{|\min U|+|\max(P\setminus U)|}.
\end{equation}
Its terms count the minimal certificates in Theorem~\ref{t:boundary}. The polynomial is invariant under order isomorphisms and under order reversal, by taking complements. It is multiplicative on disjoint unions because an up-set splits independently and its two boundaries split as disjoint unions. In particular for a chain $C_n$ of $n\ge1$ points and an antichain $A_n$,
\begin{equation}
               B_{C_n}(t)=2t+(n-1)t^2,\qquad
               B_{A_n}(t)=2^n t^n.
\end{equation}

\begin{proposition}[A first moment formula]\label{p:moment}
For the incomparability suborder $P_{\parallel p}$ of the points incomparable with $p$,
\begin{equation}
                          B'_P(1)=2\sum_{p\in P} j(P_{\parallel p}).
\end{equation}
\end{proposition}
\begin{proof}
An up-set having $p$ as a minimal positive contains $\uparrow p$, misses all strictly smaller points and permits an arbitrary up-set on the incomparable suborder. Any point above a selected incomparable point and comparable with $p$ must lie above $p$, so the construction gives all possibilities. These choices are counted by $j(P_{\parallel p})$. Toggling $p$ pairs these up-sets with those in which $p$ is a maximal negative. Sum over all $p$.
\end{proof}
Equivalently the derivative is twice the number of edges of the complex in Section~\ref{s:geom}. This follows since the boundary counts the possible one-bit neighbours at each vertex. We have related the cost of certifying an answer to a geometric degree sum, with a different formula in terms of the underlying test order.

\subsection{A family that records all possible continuations}
For a finer invariant, define a rooted, edge-labelled object recursively. The root associated with $R$ has one pair of outgoing branches for each $p\in R$. The pair ends at the objects for $R\setminus\uparrow p$ and $R\setminus\downarrow p$. Identify isomorphic residual orders if desired, carrying the renamings on the corresponding edges. Stop at the empty order. The depth of this construction is at most $|P|$. The maximum and minimum operations in~\eqref{e:minimax} evaluate it, while the expected cost~\eqref{e:expect} needs a measure as additional data.

\begin{proposition}\label{auto:II:3}
Suppose two such recursive descriptions are isomorphic, preserving the pairing of branches and permitting interchange of the two answers inside any pair. Then they have the same $j$ and $d$. If query weights are carried by the isomorphism they have the same $D_w$.
\end{proposition}
\begin{proof}
At the empty order the values are $1,0,0$. At any nonempty root the leaf count of target possibilities is the sum of the two counts for either chosen question. The worst-case recursions use only the sets of pairs and their weights. Induction on height gives all three assertions.
\end{proof}
This construction is a sufficient invariant and can be large. Finding a smaller one for a restricted family of orders is a precise alternative to postulating a universal scalar of mathematical creativity.

\subsection{Recursive theory generation without maximality}
We now remove the strongest assumption of Sections~\ref{s:geom}--\ref{s:invent}. Let $h$ be the only new letter. From Part I, Appendix A, an extension of the old model lattice $L$ corresponds to a down-set $A\subseteq L$ and a meet-closed family $B$ containing $1$ and $L\setminus A$. The old model $F$ occurs without $h$ exactly when $F\in A$, and with $h$ exactly when $F\in B$. Intersecting a lift without $h$ with any other lift proves the down-set condition, and the converse construction is verified by taking intersections. Assume that all old-input answers have specified $A$.

An intervention at $x\in L$ supplies $x$ and $h$ and reads the complete old result
\[
                      b_B(x)=\bigwedge_{y\in B,\ x\le y}y.
\]
This is a form of closure query, a standard subject in the learning of definite Horn formulas \cite{arias,wild}. We impose no bound on the number of rules in an unknown presentation and no equivalence-query oracle. Bounds with other access models do not directly decide the cost here.

\begin{theorem}[Cost of losing maximality]\label{t:loss}
Suppose $A=L$. At most $|L|-1$ full interventions suffice. For a Boolean base $L=\Pow(V)$ on $n\ge2$ letters, at least
\begin{equation}\label{e:middle}
               \binom nk+\binom n{k+1}=\binom{n+1}{k+1}
               \qquad(0\le k\le n-2)
\end{equation}
may be necessary in the worst case. In contrast a maximal extension over the same base, with initially unknown old-input table, can be identified by $n$ point tests and requires that many in the worst case.
\end{theorem}
\begin{proof}
Query every old model except $1$ and collect the fixed answers, adjoining $1$. This determines $B$. For the lower bound take the target
\[
                  B_k=\{x:|x|\le k\}\cup\{V\}.
\]
It is intersection-closed. Each $k$-element row $z$ may be removed while retaining intersection closure, since its only strict superset in the family is the top. The closure table changes only at $z$. Every proper subset of $z$ remains fixed and every set not contained in $z$ has unchanged upper bounds.

Each $(k+1)$-element row $y$ may instead be added alone. All proper subsets of $y$ are present already, and intersecting it with $V$ gives $y$. This time only the answer at $y$ changes. Thus every intervention in the two indicated layers is compulsory on the target $B_k$. They are proper layers by the upper bound on $k$. In the maximal problem the irreducibles of the Boolean lattice are its $n$ coatoms, an antichain, so apply Proposition~\ref{p:chain2}.
\end{proof}
For $n\ge3$ take $k=\lfloor n/2\rfloor$. Its binomial coefficient is a largest coefficient and at least $2^n/(n+1)$ by averaging. For $n=2$ take $k=0$. Thus the lower bound is exponential up to a polynomial factor, even though each query returns a full set and all old-only observations have been given for free. The comparison uses two different target populations. Indeed a maximal extension always has $h$ in the closure of the old top, whereas $A=L$ excludes this. The theorem compares the price of two research assumptions and does not assert that the same transcript is possible under both.

\begin{example}[A pitfall in proving necessity]
On a four-point lattice consisting of $0$, two atoms $a,b$ and $1$, the two-layer argument gives three tests, equal to $|L|-1$. On the lattice consisting of $m$ atoms, bottom and top, querying $0$ first gives $1$ if $B=\{1\}$, an atom if that is the unique least proper row in $B$, and $0$ otherwise. One cannot simply vary $B=\{1\}$ by adding an arbitrary unasked atom while keeping the answer at $0$ fixed. The lower bound needs individual differences on a common comparison target, as in the two-layer construction.
\end{example}

\subsection{The exact conditional problem}
Return to arbitrary known $A$. After receiving answers $t(x)$ at inputs $D\subseteq L$, define
\begin{align}
 K&=\langle(L\setminus A)\cup t(D)\rangle_\wedge,\\
 M&=\{z\in L:\forall x\in D,\ x\le z\Longrightarrow t(x)\le z\}.
\end{align}
Here the brackets include the empty meet. A consistent transcript satisfies $x\le t(x)$ and $K\subseteq M$. The possible families $B$ are exactly the intersection-closed families with $K\subseteq B\subseteq M$. Indeed every output must be present and every present row must respect the reported lower bounds. Conversely these conditions make each prescribed output the least permitted fixed row above its input. The endpoints are themselves closed under meets. This is the interval test of Part I, Theorem A.3.

\begin{theorem}[A complete recursive state]\label{t:interval}
For a consistent state $(K,M)$, interventions at every $z\in M\setminus K$ are informative, and at most $|M\setminus K|$ further such interventions suffice for identification. An answer $y$ to a general query $x$ updates the state by
\begin{align}
 K'&=\langle K\cup\{y\}\rangle_\wedge,\label{e:kupdate}\\
 M'&=\{z\in M:x\not\le z\ \text{or}\ y\le z\}.\label{e:mupdate}
\end{align}
The exact optimum $D(K,M)$ for complete identification is zero when $K=M$ and otherwise is
\begin{equation}
        1+\min_{x\ {\rm informative}}\ 
           \max_{y:\,x\le y,\ K'\subseteq M'} D(K',M').
\end{equation}
\end{theorem}
\begin{proof}
At an optional $z$ the endpoint $M$ answers $z$ and $K$ answers strictly above it. If the actual answer is $z$, then $z\in K'$. Otherwise $z\notin M'$. Each such question decreases the number of optional elements. The update formulas follow by adding the requirement that $y$ be fixed and be least above $x$. They give the stated consistency test since $M'$ is closed under all meets and contains $1$.

For an informative question any attainable answer strictly reduces the set of compatible families, because a different answer was possible. If neither endpoint changed the set would be identical. Thus recursion is well-founded. Condition on the first question and use optimal continuations, as in Theorem~\ref{t:minimax}.
\end{proof}
A query outside $M\setminus K$ can still be useful if it is outside $M$ and compares several possible fixed rows at once. The recurrence therefore minimizes over all informative inputs. Restricting the search to tests of optional fixed rows is justified for the displayed linear upper bound, not as an optimality theorem.

\subsection{A sufficient certificate for the stopping decision}
For any $z\in M\setminus K$, the two endpoint families provide concrete rival explanations agreeing with all data so far. If $K=M$ the equality and the derivations of the two bounds provide a certificate that no ambiguity remains. This duality makes the choice of a stopping rule open to independent audit. One can challenge an early stop by a single optional row, and challenge a late stop by proving equality of the endpoints.

The three directions now concern distinct features of the same research task. The space of theories specifies allowable changes. An invariant records what a selected comparison preserves. Recursive theory generation uses the resulting failures of identification to change the next question. The relation between them is an actual update~\eqref{e:kupdate}--\eqref{e:mupdate} in the one-letter problem. Extending this relation to richer theories is a new mathematical task.

\section{An executable investigation}\label{s:pilot}
\subsection{The pilot and the question it can decide}
We use three fragments with explicit links. The first is derivability in a system of positive rules. The second is the interpretation by models of those rules, including monotone predicates on a finite order. The third is the evolution of a deterministic state under finite lists of actions. They are small enough to admit separate mathematical proofs, general declarations in Lean and executable experiments on finite data. We ask whether the proposal that counting alternatives predicts the cost of discovery survives these comparisons.

There are two distinct claims of correctness in this section. One is that a particular general implication has been checked as a Lean declaration. The other is that a program returned a particular finite table when run, accompanied by a description of the calculation and independent checks on it. The second kind of evidence does not transfer automatically to a universal claim about the program. The mathematical proofs in the preceding sections remain necessary.

\subsection{A controlled rejection and a revised assertion}
Consider the proposed law
\begin{equation}\label{e:wrong}
                         d(P)=\lceil\log_2 j(P)\rceil .
\end{equation}
It holds for chains and antichains. It also holds on the order $p<q,p<r$ with incomparable $q,r$. The counts are five and three, and the information lower bound agrees with the policy that inspects every point. These three positive examples suggest a conjecture. They do not show that a permitted question realizes a suitably balanced split at every later stage.

The order~\eqref{e:fence} refutes~\eqref{e:wrong}. The failure can be represented as a pair consisting of the tested order and the up-set $\{b,d\}$. Its five single-bit neighbours are legal. A checker can verify these five memberships in the candidate family without computing a minimum over decision trees. The revised statement is
\begin{equation}\label{e:revision}
       \max\{\lceil\log_2 j(P)\rceil,\beta(P)\}
                        \le d(P)\le |P|.
\end{equation}
Both terms on the left are needed. For a long chain the first dominates. For the fence the second dominates. It is natural to conjecture equality on the left after the revision. Even that stronger test of difficulty can be insufficient.
\begin{proposition}[A second rejection]\label{p:reject}
There are finite orders for which $d(P)$ exceeds both lower bounds in~\eqref{e:revision} by arbitrarily large amounts.
\end{proposition}
\begin{proof}
Take $r$ independent chains of four points. Each has five possible thresholds and optimal cost three. Each has maximum certificate size two. By independence,
\[
            j(P)=5^r,\qquad d(P)=3r,\qquad\beta(P)=2r .
\]
The cost assertion uses Theorem~\ref{t:add}. The certificate assertion follows by taking the union of certificates in the independent factors. Both $3r-2r$ and $3r-\lceil r\log_2 5\rceil$ tend to infinity.
\end{proof}
The missing term is an effect of the set of permitted operations. A hypothesis count and a maximum local boundary both ignore the need to solve several restricted decision problems separately. The recurrence remains exact. This is a case in which a more complex invariant is justified by a proof that two simpler proposed substitutes lose information.

\reading{Repeated four-point chains. The solid curve is the exact optimum, the dotted one the largest individual certificate and the dashed one the binary counting bound. Integers are connected only to aid comparison.}{
\draw[go](0,0)--(8.65,0)node[right]{$r$};
\draw[go](0,0)--(0,5.3)node[above]{queries};
\foreach \x in {1,...,8}{\draw[ink](\x,0)--++(0,-.09)node[below,font=\footnotesize]{$\x$};}
\foreach \y in {5,10,15,20,25}{\draw[ink!18](0,.2*\y)--(8.1,.2*\y);\node[anchor=east,font=\footnotesize]at(0,.2*\y){$\y$};}
\draw[ink,very thick](1,.6)--(8,4.8);
\draw[lake,thick,dashed]plot coordinates{(1,.6)(2,1)(3,1.4)(4,2)(5,2.4)(6,2.8)(7,3.4)(8,3.8)};
\draw[rust,very thick,dotted](1,.4)--(8,3.2);
\foreach \x in {1,...,8}{\fill[ink](\x,.6*\x)circle(1.6pt);}
\node[note,anchor=west,text=ink] at (.4,4.75){$3r$ exact};
\node[note,anchor=west,text=lake] at (.4,4.15){$\lceil r\log_2 5\rceil$ counting};
\node[note,anchor=west,text=rust] at (.4,3.55){$2r$ certificate};
}

\subsection{The formal fragment}
The statements that have been checked in the proof assistant, the names of their declarations and the scope of that
check are recorded in Appendix~\ref{a:lean}. The mathematical arguments of this section stand independently of that
record.

\subsection{Two computations for maximal theories}
The first computation encodes a finite order by listing distinct subsets of a small set of coordinates as binary masks. Comparison is inclusion, tested by bitwise intersection. An ideal of unresolved statuses is not assumed in the program. The current residual set is represented by an arbitrary mask on the list of points. For each permitted first point the program records its two child masks, their counts and the maximum of their two optimal depths plus one. Recursion terminates since the selected point is deleted in both branches.

There is a second path to the outcome count. List every subset of the given point order and keep it only if all its members have their upper sets included. Route each such target through the computed tree, choosing the least input index whenever several actions minimize the worst cost. At each node compare the number of still compatible explicitly listed targets with the count obtained from recursion. At a leaf the remaining list must consist of just the original target. Finally compare the longest simulated path and the reported optimum. These checks test the upper tree. Optimality also requires the lower argument of Proposition~\ref{p:dual}.
\begin{table}[htbp]
\centering\small
\caption{Point queries for seven labelled test orders. The cube is the inclusion order on the eight subsets of a three-element set.}\label{tab:queries}
\begin{tabular*}{\textwidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
Order&Points&Targets&Counting bound&Optimum\\
\midrule
Chain&4&5&3&3\\
One minimum, two maxima&3&5&3&3\\
Four-point square&4&6&3&3\\
Two independent pairs in chains&4&9&4&4\\
Three-dimensional cube&8&20&5&6\\
Five-point fence&5&13&4&5\\
Antichain&4&16&4&4\\
\bottomrule
\end{tabular*}
\end{table}
The cube deserves an analytic check. Write its points as subsets of $\{1,2,3\}$. The target consisting of sets of size at least two has three minimal positives and three maximal negatives, forcing six queries. For an upper bound partition the order into two squares by whether it contains $3$. Ignore the comparisons between the squares, identify each separately by three queries and combine the outputs. A square has a three-query strategy. Ask one of the incomparable middle points. Each answer deletes a two-point chain and leaves a chain of two. The total is six, matching the bound.

The twenty targets of the cube can also be counted via antichains of minimal positives. There is an empty antichain and eight one-element antichains. Of the $\binom82=28$ pairs, $3^3-2^3=19$ are strictly comparable, by giving each coordinate the states absent from both, new in the larger, or present in both, then deleting equal pairs. This leaves nine incomparable pairs. There are two antichains of size three, the two middle layers. Indeed a mixed antichain of one singleton and one doubleton has complementary members and cannot accommodate a third point. No larger antichain exists by the same observation. The total is $1+8+9+2=20$.

\subsection{Transport from Part~I}
As a further check the program reads the 61 bases on three old letters from the census of Part I. For each it computes the membership-query depth on the irreducible order and checks that the number of possible up-sets agrees with the count of maximal one-letter extensions. Grouping the 61 bases by optimal depth $d$ gives
\begin{equation}
 \begin{array}{c|rrrrr}
 d&0&1&2&3&4\\ \hline
 \text{number of bases}&1&7&27&20&6 .
 \end{array}
\end{equation}
This population weights each labelled base once. Weighting each extension once would be a different distribution. The calculation is a bridge between the two questions of this work. The first classification supplies the space of candidates. The second calculation supplies the cost of distinguishing them with admissible tests.

\subsection{A computation outside maximality}
Now begin with $A=L$, so that every old model may withhold $h$. The computation generates all families $B$ containing the top and closed under pairwise meets. Each family gives a complete table of answers $x\mapsto b_B(x)$. Starting with the entire list, it partitions each current sublist by every informative column. It stores the list of remaining candidate indices as the identifier for a subproblem.

For each visited subproblem the intersection and union of the candidate families are calculated. The program checks that every enumerated family lying between these bounds occurs in the subproblem. In each answer branch it checks the lower and upper updates~\eqref{e:kupdate}--\eqref{e:mupdate} against the new intersection and union. The combinatorial recursion on candidate lists and the algebraic recursion on intervals therefore check one another. The program explores every informative branch. It visits every distinct compatible list reachable by informative queries for the examples in Table~\ref{tab:interventions}.

\begin{table}[htbp]
\centering\small
\caption{Full interventions with $A=L$. The last column counts distinct reachable compatible lists, including terminal lists.}\label{tab:interventions}
\begin{tabularx}{\textwidth}{@{}Xrrrr@{}}
\toprule
Base&$|L|$&Candidates&Cost&Lists\\
\midrule
Square&4&7&3&20\\
Chain&4&8&3&21\\
Chain&5&16&4&55\\
Square with a new top&5&14&3&49\\
Pentagon&5&13&4&49\\
Three atoms with bounds&5&12&4&51\\
Boolean cube&8&61&6&502\\
\bottomrule
\end{tabularx}
\end{table}
Two entries serve as safeguards against overinterpretation. The two five-element orders with 49 reachable lists have different optimal depths. An exact count of the states retained by the recursion is therefore insufficient to predict the depth. Also the cube has $|L|-1=7$ proper inputs, yet six questions suffice. The upper bound of Theorem~\ref{t:loss} can be strict.

\subsection{The first choice on the cube}
For the Boolean cube, code the three coordinates by $1,2,4$ and use integer addition for disjoint union. An optimal first question is $x=1$. The possible answers are $1,3,5,7$. The computation gives the following four subproblems.
\begin{equation}\label{e:branches}
 \begin{array}{c|rrrr}
  y&1&3&5&7\\ \hline
  \text{remaining families}&29&9&9&14\\
  \text{minimum further cost}&5&3&3&3
 \end{array}
\end{equation}
The counts sum to 61, and the worst subsequent depth is five. Querying $0$ instead raises the worst total to seven. Symmetry makes the three singleton choices equivalent. The search also finds the three two-element choices optimal.
\reading{Full interventions on the Boolean cube. A singleton query leaves four possible answers. Below each child is the remaining cost computed by recursion on the compatible families.}{
\node[box,text width=2.2cm,minimum height=0.8cm](a) at (4.2,3.0){61 families\\ask $1$};
\foreach \x/\y/\n/\d in {0/1/29/5,2.8/3/9/3,5.6/5/9/3,8.4/7/14/3}{
\node[test,text width=2.2cm,minimum height=0.8cm](v\y) at (\x,.8){$\n$ families};
\draw[go](a)--node[note]{$\y$}(v\y);
\node[note] at (\x,-.05){$d=\d$};}
}
The two-layer construction for $k=1$ gives the lower bound six on the cube. In the appendix we provide a direct strategy proving sufficiency, so that the optimum can be checked without trusting the exploration of the 502 lists.

\subsection{What the pilot demonstrates}
The finite example begins with an incorrect generalization, records a counterexample, revises the proposed lower bound and finds a second obstruction by an independent product construction. It translates positive derivability to a semantic condition and tests the boundary of what an intervention can reveal. The mathematics, scripts and Lean declarations play different roles in this chain. No claim is made that a deployed autonomous system selected this research problem or wrote and independently accepted its own metatheory.

For a larger trial one would preserve the same distinctions. A claim of novelty should be assessed against previously available definitions, a claim of proof against a declared checker, a claim of utility against a task chosen independently of the generator. The outputs required to challenge each claim differ. The finite pilot identifies a concrete reason to retain all three.

\section{Conclusion: the change of question}\label{s:concl}
Part~I treated a concept through the theories in which it may be used. Once the order of tests was fixed, the missing complements of principal ideals determined a minimal set of new names. Part~II has asked how that order is used by an investigator, how a useful question can fail to be expressible and how much of an earlier investigation must survive a change of rules.

Several of the resulting distinctions are sharp. A finite order can support a contractible complex of choices while making it expensive to identify a vertex. The shortest certificate of a proposed answer can be much smaller than the depth of an optimal search tree. A conservatively introduced predicate may have consequences that remain invisible after exhaustive testing of old inputs. An archive which suffices for additions can be insufficient for withdrawals. In each case a proposed identification becomes a theorem or is refused by a specific witness.

The strongest philosophical claim we advance is that the production of a question can itself be a form of mathematical work susceptible to proof and refutation. This is a conditional claim. It requires an account of what the investigator regards as observable, what actions it may take and what differences it proposes to ignore. Once these have been supplied, the choice of a language can be criticized in terms of the distinctions it loses.

A further question has been implicit throughout. We have assumed that an observer can name the possible tests, or at least define their allowed transformations. In a new mathematical world the observers may each possess only a fragment of such a language. Before determining which experiment to ask next, one must decide whether their fragments can represent a single world at all. This is the question taken up in Part III.

\appendix
\section{The Boolean cube without a search program}\label{a:cube}
\subsection{A strategy with a proof of optimality}
Let $V=\{a,b,c\}$ and $L=\Pow(V)$. Assume $A=L$ and let $B$ be unknown, meet-closed and containing $V$. A query at $X$ returns $b_B(X)$, the smallest member of $B$ containing $X$. We prove the value six from Table~\ref{tab:interventions} by a short strategy. Throughout, a set is called fixed if it belongs to $B$.

Begin by asking all three singleton questions. A positive fixed-point answer decides that the singleton is fixed. If $\{a\}$ is not fixed its answer is one of $\{a,b\},\{a,c\},V$. In the first case $\{a,b\}$ is fixed and $\{a,c\}$ is not, because the intersection of the two would be the absent singleton. In the second case the roles reverse. In the last case neither two-element superset is fixed. Thus a nonfixed singleton decides both its two-element supersets. The same holds at $b,c$.
\begin{enumerate}
\item If every singleton is fixed, their intersections force the bottom to be fixed. At most the three pairs remain to be inspected.
\item If exactly two are fixed, the bottom is again fixed. The unique nonfixed singleton determines both pairs through it. Only one pair can still be unknown.
\item If at most one is fixed, every pair contains a nonfixed singleton and is decided. Only the bottom can remain.
\end{enumerate}
All paths use at most six questions. The family consisting of the three singletons, the empty set and the full set has the property that any one singleton can be deleted or any one pair added, with a change at only that input. This is Theorem~\ref{t:loss} at $k=1$. It forces all six questions and proves optimality.

The program allows a two-element input first as well. To see why this can succeed, query a pair and then all three singletons. If every singleton is fixed the bottom is forced and only two pairs are undetermined. If exactly two are fixed there is at most one missing pair. If fewer are fixed there is at most the bottom to check. The total is at most six in all cases. If the first question is instead at the bottom, the lower-bound family forces six further tests since all its six neighbours have the same bottom answer. This proves the stated optimal first moves without machine assistance.

\subsection{Counting the four first branches}
We also verify the four cardinalities in~\eqref{e:branches}. Write $0,a,b,c,ab,ac,bc,1$ for the eight subsets. For a prescribed set $T$ of fixed pairs, let $D(T)$ be the set of vertices incident with two selected pairs. They are exactly the singletons forced by intersecting pairs. Given $T$, choose any set $S$ of fixed singletons containing $D(T)$. The bottom must be fixed if $|S|\ge2$ or a selected singleton lies outside some selected pair. In the absence of either condition it may be chosen freely. This list of rules is sufficient since it tests intersections of every two proper nonempty rows.

\key{Answer $ab$ at $a$}
The singleton $a$ must be absent, $ab$ present and $ac$ absent. If $bc$ is absent as well, $S$ is any subset of $\{b,c\}$. In order $\blank,\{b\},\{c\},\{b,c\}$ the counts for choosing the bottom are $2,2,1,1$. If $bc$ is present, $b$ is forced and $c$ optional. With only $b$ present both choices of bottom are available. With $b,c$ both present only one is available. This gives $6+3=9$. By symmetry the answer $ac$ gives nine.

\key{Answer $1$ at $a$}
Both $ab,ac$ are absent as is $a$. If $bc$ is absent, the four choices of $S$ have bottom multiplicities $2,2,2,1$. If $bc$ is present the same counts apply since both possible singletons lie in it. This gives fourteen.

\key{Answer $a$ at $a$}
Now $a$ is fixed. Partition by whether $bc$ occurs. In its absence the four choices for $ab,ac$ leave $b,c$ free. The bottom is optional for $S=\{a\}$ and forced for the other three choices, giving $4\cdot5=20$. In the presence of $bc$ the bottom is forced by $a$. Selecting $ab$ forces $b$ and selecting $ac$ forces $c$. For each of $b,c$ there are three assignments to its singleton and associated pair, so the count is nine. The total is 29. Summing the four cases yields 61.

\subsection{A generalization of the singleton strategy}
For $n\ge3$ consider the same problem on $\Pow(V)$ with $|V|=n$. One can always save at least one question compared to checking all proper rows.
\begin{proposition}\label{p:save}
With $A=L$ and $n\ge3$ the optimal worst-case cost satisfies
\[
                 \binom{n+1}{\lfloor n/2\rfloor+1}
                            \le D\le2^n-2 .
\]
\end{proposition}
\begin{proof}
The lower bound was proved in Theorem~\ref{t:loss}. First ask all singleton questions. When at least two singletons are fixed the bottom is forced. Otherwise some singleton $\{x\}$ is not fixed. Its answer $Y$ properly contains it. If $Y\ne V$, this determines the fixed status of the previously unqueried proper nonsingleton $Y$. If $Y=V$, any pair containing $x$ is forced to be nonfixed, and a proper pair exists since $n\ge3$. In all cases at least one proper row outside the singleton questions need not be queried. Query every remaining undecided row.
\end{proof}
A larger saving follows when many singletons fail to be fixed. Choose for each such $x$ an element $z_x\in b_B(\{x\})\setminus\{x\}$. Every set containing $x$ but omitting $z_x$ is nonfixed, since its closure contains $z_x$. There are $2^{n-2}$ such sets, of which only one is a singleton. This estimate can be used after a specific answer. The lower-bound family in which all small sets are fixed prevents using it as an unconditional estimate for the first step.

\section{Reproducibility and boundary tests}\label{a:replay}
\subsection{A verifier for a policy table}
A policy record for a nonempty residual order consists of the current mask, a proposed depth, an optimal first index and two child masks for every admissible index. There are two independent requirements. The children at an index must be the two exact deletions from the order. The costs must satisfy the minimax equation on those children.
\begin{proposition}[Verification by descending cardinality]\label{p:verify}
Suppose the record for the empty mask has depth zero. If every record reachable from a root includes all legal first indices, gives their correct child masks, references existing records and satisfies the minimax equation with a minimizing distinguished index, the root depth is optimal. Following distinguished indices terminates and identifies every compatible target.
\end{proposition}
\begin{proof}
Induct on mask size. Both children are smaller by membership of the queried point in its own up-set and down-set. Theorem~\ref{t:res} identifies the compatible questions in each child. The induction hypothesis therefore gives their actual optimal costs, and~\eqref{e:minimax} gives the result at the parent. Along a selected path at least one bit is fixed per step, proving termination. The forced answers together with the recorded answers determine the unique target at the empty mask.
\end{proof}
A separate verifier partitions explicit target lists at every proposed index. It reconstructs the unresolved coordinates from the bit positions on which those targets differ. Two deliberately damaged copies of the records, one omitting an alternative and one understating the depth, are rejected. The complete set of legal first indices is needed for the lower bound. A table giving only the preferred action at every node can prove an upper bound while hiding an untested, more economical alternative. This distinction also applies to a comparison of competing mathematical languages. A successful translation in one direction does not certify an optimality claim about the chosen translation.

\subsection{Negative tests for a checker}
An evidence system is easier to trust when one can identify the exact input which must fail. In addition to positive examples we use the following mathematical controls.
\begin{enumerate}
\item On a two-point chain $p<q$, the answers $+p,-q$ must be rejected. Any acceptance would contradict upward closure.
\item At a singleton residual order a depth of zero must be rejected since two up-sets remain. If reflexivity is accidentally omitted from the computed principal sets, the two children may repeat the parent. This must also be rejected.
\item In the square lattice $0<a,b<1$, let $A=L$ and prescribe $t(a)=a$, $t(b)=b$, $t(0)=1$. The intersection of the first two forced rows is $0$. The last answer forbids that row. Thus $K\not\subseteq M$ in Theorem~\ref{t:interval}.
\item If the answer to an intervention at $a$ is an incomparable $b$, the condition $a\le b$ fails before one can use the two endpoint families.
\end{enumerate}
Each control isolates one requirement. A timeout in a larger experiment is a different outcome from the rejection of these inconsistent data.

\subsection{What can be reproduced}
The supplied programs use integer masks only for the small universes documented in the tables. They should not be interpreted as implementations for arbitrarily many coordinates. In particular ordinary JavaScript bitwise operations have a finite word size. The mathematical statements quantify over finite orders without that restriction. A larger implementation would need a new representation and corresponding tests of its operations.

Run the census before the decision computation because the latter reads the list of three-letter bases. The intervention computation generates its own families. The input orders, the machine-readable result tables and a replay script accompany the programs. The Lean declarations are independent of these data files. The formal file contains the proofs themselves and the axiom-report commands. A successful replay of those statements requires no numerical table as an axiom.

\subsection{Archive of computational files}
File names appear only in this table; the activities they record are described in the text.
\begin{center}
\begin{tabularx}{\textwidth}{lX}
\toprule
file & content\\
\midrule
\texttt{pilot/Research.lean} & formal declarations of the pilot (Lean 4.35.0)\\
\texttt{pilot/decision.cjs} & minimax recursion on finite orders\\
\texttt{pilot/decision.json} & computed depths for the recorded orders\\
\texttt{pilot/interventions.cjs} & families closed under pairwise meets\\
\texttt{pilot/interventions.json} & computed intervention tables\\
\texttt{pilot/check-decision.cjs} & verifier for a policy table and its controls\\
\bottomrule
\end{tabularx}
\end{center}

\section{The formal fragment in Lean}\label{a:lean}
The declarations below belong to the executable investigation of Section~\ref{s:pilot}. Their names, the toolchain and the
extent of the kernel check are recorded here only; the text of the main body refers to this appendix.

The formal development uses Lean 4.35.0. Its only explicit import is \texttt{Std}. For each type $\alpha$, a family is a predicate $\alpha\to\mathrm{Prop}$. The order fragment takes a relation $r$ with explicit reflexivity and transitivity hypotheses where needed. Antisymmetry and finiteness are unnecessary for the declared consistency and propagation lemmas. The following table lists all the reported declarations. Their namespace is \texttt{Research}.
\begin{table}[htbp]
\small\centering
\caption{Scope of the proof-assistant calculation. Each row corresponds to a checked declaration with the given mathematical content.}\label{tab:lean}
\begin{tabularx}{\textwidth}{@{}lX@{}}
\toprule
Name&Assertion\\\midrule
\texttt{extremes}&The positive closure and complement of the negative closure are admissible for compatible data.\\
\texttt{bounds}&Any admissible predicate obeys both propagated bounds.\\
\texttt{conflict\_iff}&Existence of an admissible predicate is equivalent to absence of a positive point below a negative one.\\
\texttt{two\_completions}&An unresolved point has two admissible completions with opposite answers.\\
\texttt{sound}&A derivation holds in every model satisfying its premises.\\
\texttt{term\_model}&Derivability is equivalent to holding in all such predicate models.\\
\texttt{substitute}&A derivation transports when its premises can be derived from the new assumptions.\\
\texttt{same\_next}&Agreement on every word persists after any common action.\\
\texttt{necessary}&Equality of summaries respecting output and transitions implies agreement on all words.\\
\bottomrule
\end{tabularx}
\end{table}

The rule language in the file allows a body to be a predicate. Its derivability type is inductively generated by the two constructors
\begin{align}
            X(b)&\longrightarrow D_R(X,b),\\
 R(A,b)\ \wedge\ \big(\forall x,\ A(x)\to D_R(X,x)\big)
                 &\longrightarrow D_R(X,b).
\end{align}
The soundness declaration uses induction on the derivation. For the converse, the predicate $x\mapsto D_R(X,x)$ is itself a model by the second constructor and contains the assumptions by the first. Instantiating the semantic assertion at this model gives the requested derivation. The result concerns propositional derivability. It does not identify equality of the two product terms separated in Section~\ref{s:meta}.

For the transition fragment, the response of a state to a word is written as the output of a left fold of the step function. The theorem \texttt{necessary} takes arbitrary functions $q,f,g$ and assumptions
\[
        o(s)=f(q(s)),\qquad q(\delta(s,a))=g(q(s),a).
\]
It transports equality of summaries by induction on the word. This is the necessity direction of the minimal-state result. The bound on the number of partition refinements is a separate mathematical argument.

A local run of Lean on the supplied file terminated successfully. Its \texttt{\#print axioms} output reported no axiom dependencies for any of the nine declarations in Table~\ref{tab:lean}. This statement is specific to those declarations and that toolchain. It gives no formal certification of the JavaScript enumerators, of the article as a whole or of any external arithmetic manuscript. The original reports about other formal projects are the ones cited in the introduction.

\section{Terminology and scope}\label{a:terminology}
Generative ontology concerns the production of objects and comparisons. Meta-foundational mathematics asks how fragments are interpreted across foundations. Generative geometry concerns spaces of admissible changes, and generative logic concerns the formation of inference rules under a stated semantics. Mathematical evolutionary dynamics concerns transformations of states and their long-term behaviour. A generative invariant must name the transformations under which it is invariant. UMIA is the proposed research architecture of Section~\ref{s:umia}. These expressions designate a programme. Their mathematical content here is limited to the indicated definitions, proofs and explicit examples.

\section{Terms and abbreviations}\label{a:terms}
Table~\ref{tab:termsII} collects the terms introduced in this part and fixes the meaning each has in the text.
{\small
\begin{xltabular}{\textwidth}{@{}lX@{}}
\caption{Terms introduced in this part and their meaning.}\label{tab:termsII}\\
\toprule
Term & Meaning\\
\midrule
\endfirsthead
\toprule
Term & Meaning\\
\midrule
\endhead
\bottomrule
\endlastfoot
The mathematics of mathematics & The study of the decisions by which an investigator chooses the next question, identifies a theory or stops.\\
Levels of generativity & Being (membership in a stated class), becoming (a history producing the object), generativity (a rule producing it uniformly), meta-generativity (an operation producing such a rule) and self-generativity (a rule available to the process that proposed it).\\
Residual order $R$ & After a consistent transcript with positive answers $Y$ and negative answers $N$, the residual order is the induced order on $R=P\setminus(\uparrow Y\cup\downarrow N)$; the consistent completions form the interval $[\downarrow N,\,P\setminus\uparrow Y]\simeq\mathcal I(R)$, and $K(R)$ is the subcomplex of $K(P)$ with the observed and forced coordinates fixed.\\
Minimax depth $d(R)$ & The smallest worst-case number of point membership queries that identifies an arbitrary up-set of $R$; it satisfies $d(\blank)=0$ and $d(R)=1+\min_{p\in R}\max\{d(R\setminus\uparrow p),\,d(R\setminus\downarrow p)\}$.\\
Certificate & For $U\in\operatorname{Up}(P)$, a set of tested points whose answers determine $U$ uniquely among the up-sets; its unique inclusion-minimal form is $L_U\cup H_U$, with $L_U=\min U$ and $H_U=\max(P\setminus U)$.\\
Intervention & An experiment at $x\in L$ that supplies $x$ and the new letter $h$ and reads the complete old result $b_B(x)=\bigwedge_{y\in B,\ x\le y}y$.\\
Distinguishing word & A word $a_1\cdots a_r$ in the action alphabet on which two states have different observable outputs; the first refinement stage separating two states equals the length of a shortest such word.\\
Cubical complex $K(P)$ & The union in $[0,1]^P$ of the cubes $C(I,S)$ over ideals $I$ and sets $S\subseteq A(I)=\min(P\setminus I)$, whose intermediate points record simultaneous admissible changes of a theory.\\
Generating invariant $B_P(t)$ & The polynomial $\sum_{U\in\operatorname{Up}(P)}t^{|\min U|+|\max(P\setminus U)|}$, whose terms count the minimal certificates; it is invariant under order isomorphisms and under order reversal.\\
Deterministic policy & A rule that chooses an experiment or a terminal output as a function of the transcript.\\
UMIA & The proposed Universal Mathematical Intelligence Architecture (Section~\ref{s:umia}): a division of responsibilities in which each accepted inference has a checkable local justification.\\
\end{xltabular}
}

\section*{Declarations}
\subsubsection*{Authorship and the use of AI}
WiseMotif.ai is an AI-native company, and the research reported here was carried out throughout with AI assistance,
including the GAI-MUA engine for reasoning and the discovery of mathematical structure, for search and for formal
verification. The ideas, the framework and the theory originate with the author, who is
responsible for the work; it is protected by copyright.

\subsubsection*{Licence}
Readers may reuse the text under the Creative Commons Attribution 4.0 International licence (CC BY 4.0); the Lean
code of the formal companion is released under the Apache License~2.0.

\subsubsection*{Data and code}
Formal companion, code and output of the computations accompany the work; the appendices describe the files and what
they check.

\subsubsection*{Competing interests}
The author declares no competing interests.
\references
\end{document}